\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{array,booktabs,enumitem,fancyhdr}
\DeclareFontFamily{OT1}{atgbold}{}
\DeclareFontShape{OT1}{atgbold}{bx}{n}{<-> cmbx12}{}
\SetMathAlphabet{\mathbf}{normal}{OT1}{atgbold}{bx}{n}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{rsfs}{}
\DeclareFontShape{U}{rsfs}{m}{n}{<-> rsfs10}{}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<-> cmsy10}{}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},pdftitle={Integral Catalysts of Width 21 for a Nonic Galois Field}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{table}{section}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-1.4em plus -.2em minus -.2em}{.62em}{\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.05em plus -.2em minus -.1em}{.40em}{\normalsize\bfseries}}
\renewenvironment{table}[1][]{\par\addvspace{.65em}\noindent\begin{minipage}{\linewidth}\def\@captype{table}}{\end{minipage}\par\addvspace{.65em}}
\long\def\@makecaption#1#2{\centering\small\textbf{#1}\quad #2\par\vspace{6pt}}
\makeatother
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\setlist{leftmargin=2.0em,itemsep=0.25em,topsep=0.4em,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}

\newcommand{\q}{\mathfrak q}
\newcommand{\fa}{\mathfrak a}
\newcommand{\ffr}{\mathfrak f}

\newcommand{\one}{\mathbf 1}
\newcommand{\Na}{N_{\mathrm{all}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\mult}{\operatorname{mul}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\disc}{\operatorname{disc}}

\newcommand{\Cyc}{\mathrm C}

\newcommand{\smalltab}{\small\setlength{\tabcolsep}{4pt}}
\newcommand{\hxn}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\title{\Large\bfseries Integral catalysts of width 21 for a nonic Galois field\\[3pt] Smith rigidity at 307, common witnesses and arithmetic classes}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}
\maketitle
\vspace{-2.1em}
\begin{abstract}
For a fixed exact tensor conversion over the compositum of the real cubic fields of conductors seven and nine, the minimum auxiliary width is known to be 21. We classify the integral catalysts of that width by a finite set of lattice records after removing content. For primitive catalysts the complete 307-primary Smith list is fixed at each site. All 63 determinantal bounds can be attained together. On the equality locus we prove that the common order contains 63 times the maximal order, and reduce the classification to two orientations over each of four algebras and ordered ideal pairs subject to an exact simultaneous test. Two tensors with the same order, oriented defect and complete Smith lists give opposite answers to this test. Evaluating disjoint parts of the resulting count gives at least \(180242976059263048736369866664987729758\) labelled classes. We specify the five remaining terms in the count.
\end{abstract}
\section{The return problem}\label{sec:intro}
How much of a catalyst can one recover from all its determinantal divisors? The prime 307 gives the width bound. For primitive catalysts of minimum width, the valuation at 307 of each Smith factor is fixed. At another prime, even the complete Smith lists and the common order can miss a cancellation between components that decides whether return is possible.
\subsection{The fixed conversion}
Let \(s,t\) be roots of the respective cubics below. Use the basis \(s^it^j\), ordered by \(3i+j\) for \(0\le i,j<3\). Throughout,
\begin{equation}\label{eq:field}\begin{gathered}
s^3+s^2-2s-1=t^3-3t+1=0,\qquad E=\Q(s,t),\quad R=\Z[s,t],\\
\beta=s+t-2,\quad\alpha=\beta^{27},\quad m=307^{27},\quad D=63\cdot307^8 .
\end{gathered}\end{equation}
Write \(C_u\) for the coefficient tensor of \((x,y)\mapsto uxy\) on \(R\), and \(A=C_1\). A witness consists of a nonzero integer tensor \(K\) of format \((n_1,n_2,n_3)\) and square integer matrices \(F_i\) of sizes \(81n_i\) such that
\begin{equation}\label{eq:return}\begin{gathered}
X=A^{\oplus8}\oplus mA,\qquad Y=C_\alpha^{\oplus9},\\
(F_1\otimes F_2\otimes F_3)(X\boxtimes K)=D^3(Y\boxtimes K).
\end{gathered}\end{equation}
Here \(\oplus\) is simultaneous direct sum and \(\boxtimes\) pairs corresponding sites. Original and auxiliary indices may mix. The right side uses the same coefficients in the same bases. In bilinear notation a site action on \(f\) is \(F_3 f(F_1^{\mathsf T}x,F_2^{\mathsf T}y)\). The \(F_i\) need not be unimodular. A tensor admitting such a witness is called genuine. We identify catalysts by independent unimodular changes at the three labelled auxiliary sites. The width is \(\max_i n_i\). The content \(g\) is the positive gcd of the coefficients, and primitive means \(g=1\).
The Galois group \(G=\Cyc_3^2\) is written additively. Its generators \(g_1,g_2\) act on \(s,t\), respectively, by \(u\mapsto u^2-2\), fixing the other generator of the field. For a line \(P\le G\) put
\begin{equation}\label{eq:states}
F=E^P,\quad B=E\times E\times F,\quad S=\OO_B,\quad
\Omega=G\sqcup G\sqcup G/P .
\end{equation}
We number the summands \(0,1,2\) and call them grades. The lines generated by \(g_2,g_1,g_1+g_2,g_1+2g_2\) give \(F_7,F_9,F_{63a},F_{63b}\), respectively. By \cite[Theorems 1.1, 1.2 and Corollary 1.3]{width}, every rational flattening rank is at least 21, the minimum width is 21 and at this width \(K\) is rationally equivalent to multiplication on one of \eqref{eq:states}. All four occur. A rational algebra isomorphism must match the cubic components, which are normal with distinct images in \(E\). Thus the four types are disjoint.
\subsection{Results}
Write \(d_{i,j}\) for the 21 positive Smith factors in divisibility order at site \(i\), and \(\Delta_{i,k}\) for the positive gcd of the minors of size \(k\) of that flattening. Put \(s_k=\sum_{j\le k}t_j\), where
\begin{equation}\label{eq:list}
\mathbf t=(0,3,3,6,9,9,9,12,12,12,15,18,18,18,21,21,21,24,27,27,30).
\end{equation}
\begin{thm}[Rigidity and classification]\label{th:main}
For genuine catalysts of width 21 in \eqref{eq:return} the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item After removal of content there are finitely many integral classes. The procedure in Theorem~\ref{th:atlas} recognizes them from coefficients, selects one representative per class and recovers witnesses.
\item For every \(i,j,k\) in range,
\begin{equation}\label{eq:sharp}
v_{307}(d_{i,j})=v_{307}(g)+t_j,\quad
g\,307^{t_j}\mid d_{i,j},\qquad g^k307^{s_k}\mid\Delta_{i,k}.
\end{equation}
Only 3 and 7 can contribute further factors. All 63 bounds \(\Delta_{i,k}\ge307^{s_k}\) can be attained together. Attainment is equivalent to \(\Delta_{i,21}=307^{315}\) for all three \(i\).
\item The jointly sharp classes are parametrized without repetition by a field \(F\), one of two critical orientations, an order \(63S\subseteq C\subseteq S\), and an ordered pair of proper ideal classes satisfying the two colons and the common test of Theorem~\ref{th:pairs}. For fixed \(C\) and fixed oriented defect, all three Smith lists together can fail to decide this test.
\end{enumerate}
\end{thm}
Denote the number in (iii) by \(\Na\). The finite sums in Sections~\ref{sec:count}--\ref{sec:end} give
\begin{equation}\label{eq:lb}
\Na\ \ge\ 180242976059263048736369866664987729758 .
\end{equation}
The exact number is open. In particular, enumerating the orders alone does not evaluate this sum. The example in Section~\ref{sec:pair} is a small instance of the obstruction in its summand.
\subsection{Related results}
The finite classification, the Smith calculation and the subsequent counts are parts of the authors\textquoteright{} study of this fixed conversion. We use the return convention and equivariant matching of \cite[Sections 1.1--1.2 and Theorem 2.1]{exact}. The general finite image theorem and decision procedure \cite[Theorems 2.7, 4.1 and Corollary 4.5]{image} concern prescribed conversion data. Here the unknown catalyst itself varies. In the quadratic problem \cite[Theorems 1.1--1.3 and Lemma 2.2]{quad}, ideals are invertible over their multiplier orders. The discriminant test in \cite[Theorem 3.1]{disc} concerns a different quadratic conversion. The joint stabilizer issue also occurs for composition tensors \cite[Propositions 2.3 and 6.3]{comp}.
The passage from matrices to ideals goes back to Latimer and MacDuffee \cite{lm}. For the irreducible case see Taussky \cite[Theorems 1--4]{taussky}, and for a modern form see \cite[Theorem 8.1]{icm}. Bhargava's balanced triples \cite[Theorems 11 and 12]{bh} concern oriented quadratic rings and cubes. We use Marseglia's distinction between weak and scalar classes at fixed multiplier order \cite[Theorem 4.6 and Proposition 5.1]{icm}, and compare the residue-space description in \cite[Theorem 7.2 and Proposition 7.3]{local}. Our extra conditions involve the additive product of two lattices and a single transformation of the original tensor. We prove the requisite compatibility statements below.

\section{Lattices and the common transformation}\label{sec:lattice}
A lattice in a rational algebra will always be full. Products of lattices mean additive spans. For \(I_1I_2\subseteq I_3\), let \(\mult(I_1,I_2,I_3)\) be multiplication in any integral bases, with the first two sites as inputs. Put \((M:L)=\{x:xL\subseteq M\}\), and use \({}^\vee\) for the trace dual. In particular \((LM)^\vee=(L^\vee:M)\).
\begin{prop}[Recognition and equivalence]\label{pr:iso}
A concise rational bilinear map of equal dimensions \(n\) with an \'etale common center of dimension \(n\) is multiplication on that center in suitable coordinates. For an integral tensor this gives lattices \(I_1I_2\subseteq I_3\). Two such presentations on \(B\) are equivalent precisely under
\begin{equation}\label{eq:iso}
(I_1,I_2,I_3)\longmapsto (a\rho I_1,b\rho I_2,ab\rho I_3),\quad
a,b\in B^\times,\quad\rho\in\Aut_\Q B .
\end{equation}
The integral common center is \(C=\bigcap_i(I_i:I_i)\).
\end{prop}
\begin{proof}
Conciseness means full flattening rank at each site. Solve the linear equations \(c_3 f(x,y)=f(c_1x,y)=f(x,c_2y)\). Each projection of this algebra is faithful by conciseness. Moving two actions to separate inputs shows that they commute. Each field factor occurs at least once on each site, hence exactly once by dimension. Choose cyclic vectors \(u,v\) on the inputs. In a basis \(b_j\) of the center the determinant with columns \(b_ju\) is a nonzero polynomial, so testing integer points terminates. Now \(f(xu,yv)=xyf(u,v)\), and the product vector is cyclic by output conciseness. Pull back the three integer bases.
For an isotopy \(h(xy)=p(x)q(y)\), substitution of 1 gives \(h=bp=aq\) with \(a=p(1),b=q(1)\) units in the rational algebra. Then \(a^{-1}p=b^{-1}q\) is unital and multiplicative. Conversely \eqref{eq:iso} identifies the multiplication maps integrally. The same substitution in the center equations for \(wxy\), \(w\in B^\times\), gives multiplication by one common element, independent of \(w\). Preserving each lattice gives the stated order. It has full rank by clearing denominators and lies in \(S\) by integrality of endomorphisms.
\end{proof}
Put \(A_i=SI_i\) and \(\q=A_1A_2A_3^{-1}\subseteq S\), the relative defect ideal. Only the saturations have been inverted. Set
\begin{equation}\label{eq:big}\begin{gathered}
\A=E^9\otimes_\Q B\simeq E^{189},\quad O=\OO_\A,\quad
\Lambda_i=R^9\otimes_\Z I_i,\\
w=(1,\ldots,1,m)\otimes1,\qquad v=(\alpha,\ldots,\alpha)\otimes1 .
\end{gathered}\end{equation}
The relative evaluation is \(r\otimes y\mapsto(rz(y))_{z\in\Omega}\) on each block. Thus \(\Aut_\Q\A=G^{189}\rtimes\Sym_{189}\). We describe \(\sigma\) by a matching from source to target, with pullback \((\sigma u)_s=\nu_e(u_t)\) on \(e:s\to t\).
\begin{thm}[A simultaneous test]\label{th:cert}
A presentation is genuine if and only if for one \(\sigma\in\Aut_\Q\A\) there exist \(a_i\in\A^\times\) with
\begin{equation}\label{eq:test}\begin{gathered}
a_1\sigma\Lambda_1\subseteq\Lambda_1,\quad
a_2\sigma\Lambda_2\subseteq\Lambda_2,\quad
a_3\Lambda_3\subseteq\sigma\Lambda_3,\qquad
a_1a_2a_3=t_\sigma=D^3\sigma(v)/w .
\end{gathered}\end{equation}
There is a finite test, including recovery of the three matrices.
\end{thm}
\begin{proof}
Both endpoints are concise over \(\Q\) by multiplication by units, so the three maps are invertible there. Write the equation as \(V(wP(x)Q(y))=D^3vxy\). Apply the substitution of Proposition~\ref{pr:iso} to \(P(x)Q(y)=w^{-1}V^{-1}(D^3vxy)\). It gives \(P=a_1\sigma,\ Q=a_2\sigma,\ V=\sigma^{-1}m_{a_3}\), where \(m_c\) denotes multiplication by \(c\). The product condition follows. Conversely substitution proves the identity, and the inclusions are exactly integrality of \(P,Q,V\). Return their matrices in the original bases, transposing the first two.
Write the inclusions as \(a_iL_i\subseteq M_i\). Set \(H_i=OL_i,\ T_i=OM_i\). Enumerate integral ideal factorizations
\begin{equation}\label{eq:allocation}
\prod_i\mathfrak b_i=(t_\sigma)\prod_i H_i T_i^{-1}
=(t_\sigma)\,\sigma(\widehat\q)/\widehat\q,\qquad \widehat\q=O(1\otimes\q).
\end{equation}
A nonintegral right side rejects \(\sigma\). Its norm is \(T=D^{5103}\) since \(\Nm(w)=\Nm(v)=m^{189}\) and \(\dim_\Q\A=1701\). In particular \(\prod_i|\det F_i|=T\), as algebra automorphisms have absolute determinant one. Require \(\mathfrak b_iT_iH_i^{-1}=(c_i)\). Take \(r>0\) with \(rT_i\subseteq M_i\), let \(U_r\) be the image of \(O^\times\) modulo \(rO\), and form
\begin{equation}\label{eq:units}
Z_i=\{\bar\epsilon\in U_r:c_i\epsilon L_i\subseteq M_i\},\qquad
\overline{t_\sigma/(c_1c_2c_3)}\ \in\ Z_1Z_2Z_3 .
\end{equation}
The membership is the test. Indeed changing a lift adds elements of \(r c_iH_i\subseteq M_i\). A solution gives \(\mathfrak b_i=(a_i)H_iT_i^{-1}\) and units \(a_i/c_i\). Conversely lift the first two residues to global units and take the third unit to be \(t_\sigma/(c_1c_2c_3\epsilon_1\epsilon_2)\). Its residue is correct and the product holds exactly. The factorization, principal ideal and unit calculations are finite in the fixed number fields. Explicit generators and bounds for the equality problem are given in Appendix~\ref{app:field}.
\end{proof}
\begin{cor}[All witnesses for fixed images]\label{cor:fiber}
Fix \(\sigma\) and \(N_i\subseteq M_i\) with \(c_i L_i=N_i\) and \(\prod ON_i=(t_\sigma)\prod H_i\). Put \(\Gamma_i=(L_i:L_i)^\times\). The sole remaining obstruction is
\begin{equation}\label{eq:torsor}
[t_\sigma/\textstyle\prod c_i]\in O^\times/(\Gamma_1\Gamma_2\Gamma_3).
\end{equation}
If it vanishes the fiber is a torsor under the kernel of multiplication \(\prod\Gamma_i\to O^\times\), of free rank 3024.
\end{cor}
\begin{proof}
All transporters are \(c_i\Gamma_i\) by division. Each stabilizer contains the units congruent to 1 modulo an integer carrying all \(H_i\) into \(L_i\), so the quotient is finite and independent of basepoints. The totally real field \(E\) has unit rank eight, giving kernel rank \(2\cdot189\cdot8\). Torsion uses precisely the kernel on the actual sign stabilizers. Enumerate images by Hermite normal form with \(\prod[M_i:N_i]=T\). Exact transport is checked as above with \(M_i\) replaced by \(N_i\), principal quotient \(ON_i/H_i\) and equal covolumes after scaling.
\end{proof}
A caution about \eqref{eq:units} is useful. In \(\Z^4\) impose equal coordinates modulo 5 and \(x_1+x_2-x_3-x_4=0\bmod25\), obtaining an order \(L\) of index 625 by writing \(x=t\one+5a\). Only the constant signs stabilize it, but \(5\epsilon L\subseteq L\) allows the six signs with equal pair sums. Six does not divide sixteen. Their coordinate products are positive, so three such multipliers cannot have product \(125(-1,1,1,1)\). Locally at 5 use \(5\) times the vectors \(\one,(1,3,2,2),(-1,1/3,1/2,1/2)\), and elsewhere \(L_\ell=\Z_\ell^4\). This example concerns the fixed ideals \((5)\) in one test, outside the nonic conversion.

\section{The critical circuit}\label{sec:critical}
The cubic discriminants are \(49,81\). At 7 the first polynomial translated by \(+2\) is Eisenstein and at 3 the second translated by \(-1\) is Eisenstein. The other polynomial is irreducible modulo the respective prime. The two cyclic fields are disjoint. Their maximal power orders have coprime discriminants, so \(R=\OO_E\) by \'etale base change locally. Each of 3 and 7 has one prime, with ramification and residue degrees both three. The trace matrices in the power bases are
\begin{equation}\label{eq:grams}
\begin{pmatrix}3&-1&5\\-1&5&-4\\5&-4&13\end{pmatrix},\qquad
\begin{pmatrix}3&0&6\\0&6&-3\\6&-3&18\end{pmatrix}.
\end{equation}
Their inverses have denominators dividing 7 and 9. Thus 63 clears the inverse evaluation. A resultant gives \(\Nm(\beta)=307\). This unramified prime has a degree-one factor, hence splits completely. Write \(\beta_a=a(\beta)\) for \(a\in G\). The unique embedding with positive valuation of \(\alpha\) at \((\beta)\) is the identity, giving valuation 27. The deficit \(27-3\cdot8=3\) is precisely \(27/9\). This equality will force rigidity.
\subsection{The positions of the exponents}
Split both factors over \(E\). The one automorphism in \eqref{eq:test} gives an equivariant permutation \(\pi\) of \(U\times\Omega\), where \(U\) consists of the nine original blocks paired with their nine embeddings. For a prime above \(\ell\) use the valuation with \(v(\ell)=1\) and write \(q_z=v(z(\q))\) for the extended ideal. For an edge \((s,\tau,z)\to(t,\lambda,z')\), saturation in \eqref{eq:allocation} gives
\begin{equation}\label{eq:slope}
q_{z'}-q_z\ge v(w_s)-v(\lambda\alpha)-3v(D).
\end{equation}
Call an edge heavy if \(w_s=m\). At \((\beta)\) put \(R_z(u)=q_{-u+z}\), using the natural translation on each grade. Translating a heavy edge gives
\begin{equation}\label{eq:circuit}
 R_{z'}(u)-R_z(u)\ge3-27\one_{u=\lambda}.
\end{equation}
\begin{lem}[Oriented defect]\label{le:profile}
The tight heavy edges in \eqref{eq:slope} at \((\beta)\) are strongly connected on the 21 states. Up to \(\Aut_\Q B\), after subtraction of \(c=\min q_z\) the positions of the exponents are as follows for one \(b+P\ne P\).
\begin{equation}\label{eq:oriented}
\begin{array}{c|rrrr}
z&0&P\setminus0&b+P&2b+P\\\hline
0&0&27&9&18\\
1&30&3&12&21
\end{array}
\qquad q_{2,jb+P}-c=6+9j\quad(0\le j<3).
\end{equation}
The two choices are distinct and each stabilizer is trivial.
\end{lem}
\begin{proof}
The directed graph on orbits has a simple circuit since each vertex has an outgoing heavy edge. Lift a circuit from a state to its translate by \(b\). Concatenate its \(b\)-translates. A missing embedding label would strictly increase its coordinate around the closed walk. Hence the labels on the original circuit meet all cosets of \(\langle b\rangle\). There are only three orbits. Thus there are three edges, \(b\ne0\), and one label in each coset. Start the lift at the cubic state \(y\). On each \(b\)-cycle of coordinates sum the three-step inequalities. The right side is \(3\cdot9-27=0\), so every constituent inequality is tight at every coordinate.
The difference \(R_y(u-b)-R_y(u)\) equals 9 except for a drop of 18 on the three labels. It is \(P\)-invariant, so the labels form a \(P\)-coset and \(b\notin P\). The cycles are aligned by \(P\). Starting at a label their values are \(M,M-18,M-9\) along subtraction of \(b\). After \(k=1,2\) steps add \(3k\) everywhere and subtract 27 at the first \(k\) labels. Consequently \(c=M-24\). Translate the unique free minimum, unique free maximum and cubic minimum independently to zero. Reading in state coordinates gives \eqref{eq:oriented}. Translates of the closed walk remain tight. Its \(P\)-translates meet at \(y\), and consecutive \(b\)-translates meet at the corresponding cubic state. Since \(P+\langle b\rangle=G\), these walks cover all three orbits and are strongly connected.
The two free multisets differ, and their distinguished points kill both translations. The quotient admits translations only, which preserve the cyclic order of three distinct values. Thus there are two orbits of size \(2\cdot9^2\cdot3=486\), with no further change of basis of the abstract group \(G\).
\end{proof}
\subsection{From tightness to integral splitting}
\begin{thm}\label{th:rigid}
At 307 every genuine width-21 catalyst satisfies \((I_i)_{307}=(A_i)_{307}\) at all sites. The shift \(c\) is \(v_{307}(g)\).
\end{thm}
\begin{proof}
Split over \(\Z_{307}\), first in the original factor, where the inverse is integral. Scale each auxiliary lattice by its saturation generator inversely, obtaining \(M_i\subseteq\Z_{307}^{21}\) projecting onto each coordinate. For fixed original source and target coordinates the full slice of the permutation is a partial bijection on the states. The input maps act backwards on it and the output forwards. Their actual weighted slices preserve \(M_i\), since the original direct summands may now be projected integrally. Each nonzero entry is integral by surjective coordinate projection. The sum of its three valuations on an edge is exactly the slack in \eqref{eq:slope}, by \eqref{eq:allocation}. Tight edges therefore carry three units.
Take a tight path from the unique minimum to the unique maximum and compose the \emph{whole} slices. Each letter has the same right side in \eqref{eq:slope} throughout its domain. Any surviving state gains at least the sum of those right sides, namely the full spread 30. Thus only the chosen endpoints survive. This word gives a unit times a matrix unit. Use the reverse order for the actual backward maps. Applying the word to a vector with the relevant coordinate 1 extracts a coordinate vector. Propagation along tight edges in the appropriate direction gives every coordinate vector by Lemma~\ref{le:profile}. This proves saturation without assuming that transposes preserve a lattice.
Multiplication is now diagonal over \(\Z_{307}\) with valuations \(q_z\). Its minimum is the valuation of the coefficient gcd, and sorting gives \(c+\mathbf t\) on each site.
\end{proof}
\begin{cor}\label{cor:defect}
The intrinsic saturated index \([A_3:A_1A_2]=\Nm\q\) has 307-valuation \(315+21c\). Its minimum is \(307^{315}\), attained exactly for \(c=0\) and \(\q\) supported over 307.
\end{cor}
\begin{proof}
Local cancellation of the invertible \(A_3\) gives the norm. Sum \eqref{eq:oriented} and use \eqref{eq:iso}. Existence follows from Proposition~\ref{pr:trace}. This index concerns saturated lattices only.
\end{proof}

\section{Finiteness before imposing equality}\label{sec:atlas}
We first need an order bound which does not use Smith optimality. We give the argument because local partitions at a split prime need not be Galois invariant.
\begin{lem}[Short words]\label{le:short}
Let \(L\) run through the partial permutation matrices on \(\Omega\) obtained by fixing a source and a target in \(U\) for \(\pi\) or \(\pi^{-1}\). Then the vectors \(L_1\cdots L_j\one\), \(0\le j\le20\), span \(\Z^\Omega\) over \(\Z\).
\end{lem}
\begin{proof}
The span with no length limit is a unital algebra since \((T\one)(W\one)=TT^{\mathsf T}W\one\) coordinatewise for words and transposes are words. Partition by equality on its indicators. Each cell indicator is a product of distinguishing indicators or their complements. Both directions of the slices then show that \(\pi\) maps each outer coordinate times a cell bijectively to another such set. This partition is \(G\)-invariant. Average \eqref{eq:circuit} over each cell. The resulting potentials still satisfy the inequalities.
For completeness any simple orbit circuit of these cells has length at least three by the missing-label argument. Rank its vertices by decreasing maximum potential. If a vertex has \(t\) maximizers then the next \(t-1\) vertices have strictly larger maximum, since fewer than \(t\) labels cannot use them all. This also rules out return in fewer than \(t\) steps. Thus \(t\) is at most the rank, and the stabilizer order divides \(t\) by freeness on embeddings. The first three vertices cost at least \(9+9+3=21\) cells. Hence the partition is discrete.
Over every field a pause in dimension growth implies permanent stability under all slices. Starting from dimension one, full dimension is reached by length 20. Taking the rational field first and then every prime field shows that the integral cokernel is finite and has no nonzero prime quotient.
\end{proof}
The length \(n-1\) is best possible for the abstract denominator argument with \(n\) states. For trivial group take adjacent swaps of \(0,\ldots,n-1\) in distinct outer blocks and exchange only the zero states of two further blocks. The slices include the projection to zero and its complement, so the partition is discrete. The order \(\Z\one+\sum_{i<n-1}p^{i+1}\Z e_i\) is preserved by \(p\) times each slice, as seen by subtracting the last coordinate. It misses \(p^{n-2}e_{n-2}\). This sharpness is restricted to the abstract hypotheses.
\begin{prop}\label{pr:bounds}
For every genuine presentation \(fS\subseteq C\subseteq S\), with \(f=(63^2D^{5103})^{20}\). If \(K\) is primitive and \(h\) generates the positive annihilator ideal of \(S/C\) in \(\Z\), then
\begin{equation}\label{eq:bound}
 h\mid f,\qquad hA_i\subseteq I_i\subseteq A_i,\qquad
 h\,3^{13}7^7 307^{30} S\subseteq\q\subseteq S .
\end{equation}
\end{prop}
\begin{proof}
Extend to \(R\), splitting only the original field. Compared with the standard direct sum \(N_i=(R\otimes I_i)^U\) the transported lattices lie between \(63N_i\) and \(N_i\), by \eqref{eq:grams}. Thus their common multiplier \(C_*\) lies between \(63M\) and \(63^{-1}M\) for \(M=(R\otimes C)^U\). Indeed multiply the two inclusions by the respective multipliers. Center equations commute with this flat extension, and weights do not affect them. The determinant bound and adjugates give \(T\pi^{\pm1}C_*\subseteq C_*\) by conjugation. Consequently \(63^2T L(R\otimes C)\subseteq R\otimes C\) for every slice. Apply Lemma~\ref{le:short} to the constant vector. The resulting lattice contains \(fR^\Omega\), hence \(f(R\otimes S)\). Faithful flatness descends the inclusion.
At every \(\ell\), \(\min q_z<v_\ell(h)+1\), since otherwise \(I_1I_2\subseteq\ell h A_3\subseteq\ell I_3\) locally. Each heavy step in \eqref{eq:slope} loses at most \(3v_\ell(D)\) since the conjugate valuations sum to \(v_\ell(m)\). At 3 and 7 there is one value per grade and a directed path of length at most two between grades, hence spreads at most 12 and 6. At 307 use Theorem~\ref{th:rigid}. Elsewhere strong connectivity gives spread zero and unramified integrality gives value zero. This proves \eqref{eq:bound}.
\end{proof}
\begin{thm}[Canonical records]\label{th:atlas}
For each \(B\) choose representatives \(A(d)\) for the ordinary ideal classes of \(S\), with ordered bases. Take \(A_1,A_2\) from this list, \(\q\) from \eqref{eq:bound} with \(h\) replaced by \(f\), and \(A_3=\q^{-1}A_1A_2\). Pull back arbitrary additive subgroups of \(A_i/fA_i\) to \(I_i\). Retain saturation \(SI_i=A_i\), integral multiplication, content one and success in Theorem~\ref{th:cert}. Take the least Hermite record in each orbit described below. This gives a bijection onto primitive genuine classes. Arbitrary genuine classes correspond to a positive integer times such a record.
\end{thm}
\begin{proof}
Order the choices and compare the three column Hermite matrices lexicographically. By \eqref{eq:iso} normalize the two input saturations independently, using their product scalar on the output. This preserves \(\q\). Proposition~\ref{pr:bounds} gives coverage. Take first the action of \(S^\times\times S^\times\) by \((u,v,uv)\), factoring through the actual unit images modulo \(fS\). Then apply \(\rho\in\Aut_\Q B\) to all data and renormalize the input saturations. Any ambiguity, including in compositions, is a pair of units already divided out. Conversely any equivalence after this step stabilizes both input saturations, so its scalars are exactly such units. This proves nonredundancy and sufficiency.
For raw coefficients reject zero, deficient ranks and centers other than \eqref{eq:states}. Center identification uses factorization of a separating element's polynomial and field isomorphism tests. Apply Proposition~\ref{pr:iso} and the finite checks, carrying basis changes back by conjugating the witnesses. Content is invariant under unimodular changes and cancels from \eqref{eq:return} in a free abelian group. Thus the same matrices work at every positive scale and distinct scales stay distinct.
\end{proof}
Two refinements locate the role of the conductor. Put \(Q=63^2D^{5103}\). A direct refinement of the partition in Lemma~\ref{le:short} costs exponents \(e_0=0,\ e_{r+1}=20(e_r+1)\) of \(Q\). Indeed refine by all forward and backward slice images of cell indicators. A new cell is isolated by at most twenty of these indicators or their complements, one for each other cell. Multiplication adds their denominator exponents. The indicators of the old cells are available as well. The process ends after at most twenty strict refinements, giving \(e_{20}=\sum_{k=1}^{20}20^k\). The linear bound replaces these products by integral spans. Moreover Theorem~\ref{th:rigid} removes the entire 307-part from the bound on \(C\), so even before equality one can use
\begin{equation}\label{eq:fzero}
 f_0 S\subseteq C,\qquad f_0=3^{204200}7^{102100}.
\end{equation}
One must keep \(307^{30}\) in the separate bound on \(\q\).
For example take multiplication on \(R\times R\times\Z[\gamma_a]\) with \(\gamma_a\) as in Appendix~\ref{app:field}. It is primitive of full ranks by the unit. Its common order is the lattice itself and has index two in \(S\), since \(\gamma_a^2=2\eta_a+\gamma_a\). This contradicts \eqref{eq:fzero}. Replacing the last order by \(\Z+q\OO_{F_{63a}}\) for primes \(q\notin\{3,7,307\}\) gives infinitely many such failures, pairwise inequivalent by their order discriminants \(q^4\disc S\). Thus the rational recognition step alone would leave infinitely many primitive classes.

\section{Three contractions and one equality locus}\label{sec:smith}
\begin{lem}\label{le:trace}
Set \(L_1=I_1,L_2=I_2,L_3=I_3^\vee\). The finite groups with invariant factors \(d_{i,j}\), padded by ones, are
\begin{equation}\label{eq:trace}
L_i^\vee/L_jL_k\quad(\{i,j,k\}=\{1,2,3\}).
\end{equation}
They all vanish precisely when \(I_3=I_1I_2,\ (I_3:I_1)=I_2,\ (I_3:I_2)=I_1\). In that case the three multipliers coincide. These statements hold locally as well.
\end{lem}
\begin{proof}
In the trace-dual output basis the coefficients are \(\Tr(a_rb_sc_t^\vee)\). The contraction onto \(\mathrm{Hom}(L_i,\Z)\) therefore has image \(L_jL_k\) under trace duality. If \(C_i\) is a basis matrix of \(L_i\), \(G_B\) the trace matrix and \(P_{jk}\) a Hermite basis of the product, it suffices to take the Smith form of \(C_i^{\mathsf T}G_BP_{jk}\), of size 21. Dualizing the first two equalities gives the two colons. Every multiplier of either input preserves the product, and every multiplier of the product preserves both colons.
\end{proof}
Theorem~\ref{th:rigid} gives the divisibilities in \eqref{eq:sharp} after cancellation of content. Away from \(3,7,307\), Proposition~\ref{pr:bounds} makes the primitive lattices locally saturated, so \(I_i=A_i\), with \(A_1A_2=A_3\). Lemma~\ref{le:trace} gives unit Smith factors. At all primes every \(d_{i,j}/307^{t_j}\) is integral. More precisely, \(g^{-1}307^{-t_j}d_{i,j}=3^{a_{ij}}7^{b_{ij}}\), with both exponent lists nonnegative and nondecreasing, starting at zero. This is a necessary shape. The finite record test decides which triples of lists occur. Thus equality of the three top products forces equality of every factor. This last inference uses genuineness.
Let \(q_{j,z}\) denote the entries in \eqref{eq:oriented} with \(c=0\), and choose the global generator
\begin{equation}\label{eq:kappa}
\kappa_j=\prod_{a\in G}\beta_{-a}^{q_{j,a}},\qquad
\kappa=(\kappa_0,\kappa_1,\kappa_2),\qquad \q=\kappa S .
\end{equation}
Use the coset of \(a\) for the cubic component, so \(\kappa_2\in F\). Write \(I,J\) for the two input lattices. A fractional \(C\)-ideal is proper if its multiplier equals \(C\). Its class is taken up to scaling by \(B^\times\).
\begin{thm}[Ordered pairs]\label{th:pairs}
Use one of the eight choices of \(F,b+P\) and an actual unital suborder \(63S\subseteq C\subseteq S\). Take two ordered proper classes subject to
\begin{equation}\label{eq:colons}
(IJ:I)=J,\quad (IJ:J)=I,\qquad
\fa=\q\cap C,\quad I_3=\fa^{-1}IJ .
\end{equation}
Keep precisely those passing \eqref{eq:test}. The resulting classes of \(\mult(I,J,I_3)\) are exactly the jointly sharp genuine classes, once each.
\end{thm}
\begin{proof}
Away from 307 apply Lemma~\ref{le:trace}. At 307 Theorem~\ref{th:rigid} gives maximality and the relative defect. The local descriptions glue, since \(\fa\) equals \(\q\) at 307 and the unit ideal of \(C\) elsewhere, so it is invertible. The three additive quotients are supported at 307 alone, each noncanonically isomorphic to \(S/\q\simeq C/\fa\). Theorem~\ref{th:63} below proves the remaining order bound using just these local descriptions and a witness. Conversely the same local computation on any data as stated gives every Smith equality, and \eqref{eq:test} is necessary and sufficient for actual return. Under \eqref{eq:iso} only the automorphism moves the defect. Its stabilizer is trivial by Lemma~\ref{le:profile}. Independent scalar changes on \(I,J\) already prescribe their product on the output. This explains why there is no further quotient by 486 or by any site permutation.
\end{proof}
\begin{prop}[A sufficient trace interval]\label{pr:trace}
If \(63S^\vee\subseteq C\), every pair in \eqref{eq:colons} is genuine. In particular all 63 minima occur together for \(C=I=J=S\).
\end{prop}
\begin{proof}
For an embedding \(\tau\) of a component and an integral basis \(u_j\) its splitting idempotent is \(\sum_j\tau(u_j)\otimes u_j^\vee\), by trace orthogonality. Thus \(63O\subseteq R^9\otimes C\) and \(63O\Lambda_i\subseteq\Lambda_i\). By Appendix~\ref{app:field}, \(O\Lambda_i=h_iO\) with \(h_3=h_1h_2/\kappa\). Take the matching in Appendix~\ref{app:match}. It gives \(r=307^{24}\sigma(v)\sigma(\kappa)/(w\kappa)\in O\). The three scalars
\begin{equation}\label{eq:lift}
63h_1/\sigma(h_1),\quad 63h_2/\sigma(h_2),\quad
63r\,\sigma(h_3)/h_3
\end{equation}
satisfy the three inclusions and have product \(t_\sigma\).
\end{proof}
For comparison, \((S,S,S)\) has the same three separate principal classes as the example, and fails by its zero defect valuations. Keeping \(\q\) itself is still insufficient. Replace the output by \(S+\Z\kappa^{-1}\). Its saturation is unchanged, but its quotient by \(S\) is cyclic of order \(307^{30}\). In the split dual the constraint \(\sum x_z/\kappa_z\in\Z_{307}\) leaves every projection free except at the unique maximum, where the projection is \(307^3\Z_{307}\) by cancellation against exponent 27. Thus the two input cokernels are cyclic of order \(307^3\). Theorem~\ref{th:rigid} excludes this primitive tensor.
There is a separate caution about unit Smith factors. Locally let \(V=\Z_\ell,\ C_0=V\one+\ell V^3\), and \(I=C_0^\vee\) in the split rank-three algebra. Thus \(I\) consists of vectors in \(\ell^{-1}V^3\) whose sum is integral. Its multiplier is \(C_0\) by duality, and \((\ell V^3)I=V^3\) by coordinate projection. Its residue quotient over the local order therefore has dimension two, so \(I\) is noninvertible and \(C_0\) is non-Gorenstein. Yet \(I\times C_0\to I\) has all three lists trivial by Lemma~\ref{le:trace}. The point here is the local inference about invertibility. Section~\ref{sec:pair} gives a noninvertible ideal in a genuine nonic example.

\section{The ordinary conductor}\label{sec:conductor}
\begin{thm}\label{th:63}
For every genuine jointly sharp class, \(63S\subseteq C\subseteq S\).
\end{thm}
\subsection{A single coordinate and its adjoint}
Only \(p=3,7\) need consideration. In this section localize by completion, write \(O_p=\OO_{E_p}\), and take the integer valuation \(v(\pi)=1\) on \(E_p\), so \(v(p)=3\). The conductor \(\ffr=(C:S)\) is an ideal of \(S\). Define, with indices modulo three,
\begin{equation}\label{eq:depth}\begin{gathered}
m_j=v(\ffr_jO_p),\quad d_j=v(\mathfrak D_{B_j/\Q_p}O_p),\quad
L_j=m_j+d_j,\quad B_p=v(D^3),\\
\gamma_j=B_p-2d_j-d_{j+1},\qquad
D_j=2L_j+L_{j+1}-B_p=2m_j+m_{j+1}-\gamma_j .
\end{gathered}\end{equation}
Here \(B_j\) denotes a local grade and \(\mathfrak D\) its different. From \eqref{eq:grams} or discriminants, \(d_0=d_1=4,2\) at \(3,7\), respectively, and \(d_2=d_0\) except for the unramified cubic (\(F_7\) at 3, \(F_9\) at 7), when \(d_2=0\) and \(3\mid m_2\). Define the cone at \(p\) by all \(D_j\le0\).
Normalize \(I,J\) to saturation \(S\) locally and put \(T=IJ\), the actual output here. Each \(A=I,J,T\) has multiplier \(C\) and \((A:S)=\ffr\). Indeed \(xS\subseteq A\) implies \(xSA\subseteq A\), and \(\ffr SA\subseteq A\) proves the converse. Hence \(SA^\vee=\ffr^\vee\). For relative evaluation \(M(A)=\im(O_p\otimes_{\Z_p} A)\) let \({}^\circ\) be dot-product duality. Evaluation of dual bases gives \(M(A)^\circ=M(A^\vee)\), and products commute with evaluation. Set
\begin{equation}\label{eq:dual}
\Delta=\diag(\pi^{L_j}),\quad (N_1,N_2,N_3)=(M(I),M(J),\Delta M(T)^\circ),\quad
N_i^\#=\Delta N_i^\circ=N_lN_h
\end{equation}
for \(\{i,l,h\}=\{1,2,3\}\), by the two colons. All six lattices have full coordinate projections. Indeed multiplying \(A^\vee\) by an element of grade valuations \(L_j\) restores saturation, and differs from \(\Delta\) after evaluation by coordinate units. For a normalized auxiliary lattice the least exponent supporting the entire single-coordinate ideal in grade \(j\) is \(L_j\). Pair against its dot dual, whose coordinate projection has valuation \(-L_j\). For the projection to a grade alone the cost is \(d_j+a_{ij}\), where \(a_{ij}\) is the exponent of the largest ideal in the auxiliary grade projection underlying \(N_i\). Write \(a^*_{ij}\) for \(N_i^\#\). The same dual argument with the projected lattice proves this assertion.
On an edge \(e\) of grades \(j\to k\) the two backward maps have weights \(x,y\) and the forward map is \(u\mapsto\nu_e^{-1}(zu)\), with \(v(xyz)=B_p\). Its trace adjoint acts backwards on \(\pi^{-d_0}M(T)^\circ\). Conjugate by \(\Delta\pi^{d_0}\). The three backward weights and their signed deficits are
\begin{equation}\label{eq:adj}
(c_{1e},c_{2e},c_{3e})=
\left(x,y,z\frac{\pi^{L_j+d_0}}{\nu_e(\pi^{L_k+d_0})}\right),
\quad r_{ie}=L_j-v(c_{ie}),\quad\sum_i r_{ie}=2L_j+L_k-B_p .
\end{equation}
Taking the same adjoint again gives forward weights on \(N_i^\#\) of valuations \(L_k-r_{ie}\). These are adjoints over \(\Q_p\). No image of a semilinear sum has been assumed to be an \(O_p\)-module.
\subsection{Forced singletons}
For a relative state \(s=(j,g)\) set \(Q_s(a)=q_{j,g-a}\) from \eqref{eq:oriented}. With \(h=1\) for a heavy edge and 0 otherwise the test at 307 reads
\begin{equation}\label{eq:allowed}
24-27h+27\one_{a=\nu}+Q_t(a-\nu)-Q_s(a)\ge0
\qquad(a\in G).
\end{equation}
Substitution gives respectively \(18,9,9\) heavy triples \((s,t,\nu)\) on the three arrows \(A:0\to1,\ B':1\to2,\ C':2\to0\), and none elsewhere. The target sets have sizes \(2,1,1\). For a direct finite check take \(P=\langle(1,0)\rangle,b=(0,1)\), iterate the \(21^2\) pairs and nine labels, and discard the label at the first negative entry of \eqref{eq:allowed}. This relabelling verifies a combinatorial comparison for every orientation. Each ordinary pair admits a label. Every target block contains exactly one \(B'\), at most two \(A\)'s and at most one \(C'\). There are nine \(A\)'s and three \(C'\)'s in total. Thus each arrow occurs alone in its grade in some block pair.
Project the range of a backward map to a grade with a single such edge and similarly its forward adjoint. The preceding costs give
\begin{equation}\label{eq:single}
r_{ie}\le\min(m_j-a_{ij},m_k-a^*_{ik}),\qquad
D_j\le3\min(m_j,m_{j+1}).
\end{equation}
If \(C_p\) has a nontrivial idempotent, the ordered source and target parts distinguish the three arrows. Thus we can isolate a singleton in the whole lattice, giving \(D_j\le0\) for each \(j\). This includes any zero \(m_j\). In this case \eqref{eq:depth} immediately gives \(m_j\le v(63)\), using the stride three when appropriate.
\subsection{Cancellation and a short integer comparison}
On any original block pair the following sum is integral for \(u\in N_i,\ w\in N_i^\#\):
\begin{equation}\label{eq:cancel}
\sum_e\pi^{-L_{j(e)}}c_{ie}\nu_e(u_{t(e)})w_{s(e)}\in O_p .
\end{equation}
A positive maximum deficit must be repeated, by taking unit projections on an isolated maximum. In a two-edge block with maximum \(\rho>0\) the two target coordinates on \(N_i\) are therefore proportional by a unit modulo \(\pi^\rho\). Indeed kill one coordinate and test the other against a unit, then subtract multiples of a vector with first coordinate 1. The same holds for the two source coordinates on \(N_i^\#\), hence on each of the other \(N_l\) by \eqref{eq:dual}, fixing the other factor with unit coordinates. Indeed the two residue kernels are proper subspaces and cannot cover the space.
A depth \(h\) congruence between a nonic coordinate and a cubic one forces \(a_{ij}\ge\varphi(h)\) on that nonic grade, where \(\varphi(h)=h\) except that one is subtracted for an unramified cubic and \(h\equiv1\bmod3\). Indeed the projected ideal must lie in a unit times \(\OO_{F_p}\) modulo \(\pi^h\). A ramified cubic fills only one dimension of each three-dimensional layer. An unramified cubic fills only layers indexed by multiples of three. The argument also works through an intermediate nonic coordinate by conjugating its embedding.
Write \((x,y,z)=(m_0,m_1,m_2)>0\) componentwise. If \(D_1>0\), each of the six blocks without \(C'\) needs an \(A\), so some block consists of \(AB'\). One of the three blocks with \(C'\) has at most one \(A\), giving \(D_2\le3\min(x,y,z)\) by repeated maxima and \eqref{eq:single}. Sort the positive parts on \(AB'\), equal for its two edges site by site, as \(u\ge v\ge w\ge0\). Then
\begin{equation}\label{eq:rho}\begin{gathered}
u\le\min(x,y,z),\quad u+v+w\ge\max(D_0,D_1),\quad
w>0\ \Longrightarrow\ u+v+w=D_0=D_1,\\
u+\varphi(u)\le y,\qquad u+\varphi(v)\le x .
\end{gathered}\end{equation}
The last two bounds use the grade \(1,2\) target congruence on the first site in this ordering and the grade \(0,1\) source congruence from the second site's dual, respectively. They imply \(D_1\le3(y+1)/2\). In both branches run \(y,z\ge1\) with \(y+2z\le2\gamma_1+3\), and \(1\le x\le y+\lfloor\gamma_0/2\rfloor\) by \eqref{eq:single}. Retain the stride and \eqref{eq:single}. When \(D_1>0\) require also the bound on \(D_2\) and existence of the three integers in \eqref{eq:rho}. Direct substitution gives Table~\ref{tab:depth}, proving Theorem~\ref{th:63}.
\begin{table}
\caption{Necessary positive profiles from \eqref{eq:rho}, with separate maxima.}\label{tab:depth}
\centering\begin{tabular}{cccccc}\toprule
\(p\)&\(d_2\)&\(B_p\)&\(\gamma\)&\(\#\)&\(\max(x,y,z)\ \text{by coordinate}\)\\\midrule
3&4&18&(6,6,6)&37&(5,4,4)\\
3&0&18&(6,10,14)&30&(6,5,6)\\
7&2&9&(3,3,3)&3&(2,2,2)\\
7&0&9&(3,5,7)&3&(2,2,3)\\\bottomrule
\end{tabular}
\end{table}

\section{A difference invisible to the Smith lists}\label{sec:pair}
\begin{thm}\label{th:collision}
In the \(F_9\) algebra there are two primitive integral tensors with the same oriented \(\q\), the same order \(C\) of index \(3^{10}\) in \(S\), and the 63 prescribed determinantal divisors. Exactly one admits \eqref{eq:return}.
\end{thm}
\begin{proof}
Take \(P=\langle g_1\rangle,\ b=g_2\). At 3 set \(\pi=t-2,\ k=\F_{27}\), writing \(\tr\) for the residue trace. In \(k[\pi]/\pi^3\times k\times\F_3\) take inverse images of
\begin{equation}\label{eq:pair}\begin{aligned}
\bar C&=\{(c+\pi^2u,c,c):c\in\F_3,\ u\in k,\ \tr u=0\},\\
\bar I&=\{(c+\pi a+\pi^2 d,c,\tr d):c\in\F_3,\ a,d\in k\}.
\end{aligned}\end{equation}
Use maximal lattices elsewhere. The quotient has dimension 13, the subspaces dimensions 3 and 7. The first is a ring with conductor exactly the kernel, since no coordinate socle is contained. Thus \(m=(3,1,1)\), \(L=(7,5,5)\). Varying \(a,d,c\) in turn shows that a multiplier of \(I\) must have zero linear term, equal scalar residues and trace-zero quadratic term. Conversely these suffice, so \((I:I)=C\). This \(I\) is noninvertible, since a principal generator over the local order would be an \(S_3\)-unit by saturation, but the indices differ. Both \((I,C)\) and \((C,C)\) satisfy \eqref{eq:colons}, with the very same contracted defect prescription.
For \((C,C)\) choose the unavoidable singleton \(0\to1\). In the two backward maps the projected grade-zero cost is \(4+3\) in each, and in the physical forward map the projected grade-one cost is \(4+1\). The sum 19 exceeds 18, independently of all matching and unit choices.
For \((I,C)\) use relative slots \(3a+j,9+3a+j,18+j\) for \((a,j)\) on the two free grades and \(j\) on the quotient. Blocks are numbered from zero, with 8 heavy. Normalize by the saturation generators \(1,1,\kappa^{-1}\), so the product is \(R_\sigma=D^3\sigma(v)\sigma(\kappa)/(w\kappa)\). Use Table~\ref{tab:heavy} for \(a,j=0,1,2\), with \(a\) varying only in the last line.
\begin{table}
\caption{Heavy row for \eqref{eq:pair}, by substitution in \eqref{eq:allowed}.}\label{tab:heavy}
\centering\begin{tabular}{ccccc}\toprule
Source&Target block&Slot&Label&\(x/7\)\\\midrule
\(3+j\)&\(j\)&15&\((0,j)\)&\(\pi^6\)\\
\(6+j\)&\(j\)&12&\((0,j)\)&\(-\pi^6\)\\
\(j\)&\(3+j\)&12&\((1,j)\)&\(\pi^6\)\\
\(18+((j-1)\bmod3)\)&\(3+j\)&0&\((1,j)\)&\(\pi^4\)\\
\(9+3a+j\)&\(3a+j\)&18&\((a,j)\)&\(\pi^5\)\\\bottomrule
\end{tabular}
\end{table}
Send the nine ordinary grade-zero slots of each block to unused grade-one slots in increasing order with label zero. In blocks \(i=0,1,2\) send \(7,2\) to \(i,6\), and in \(i=3,4,5\) send \(6,3\) to \(i,7\). Send \(2,2,2,3\) from block 6 to \(3,4,5,6\), and all of block 7's nine to 8. Choose \(x/7=\pm\pi^6\) with signs summing to zero modulo 3 in each group. Send 18 of the remaining grade-one sources to grade two, the other 54 and all 24 remaining cubic sources to grade zero, taking any allowed labels. On these last terms set \(x/7=\pi^{L_j}\) on source grade \(j\). Throughout take \(y=7\pi^{L_j}\) and \(z=R_\sigma/(xy)\).
At 7 all valuations are 3. At 3 the second and third maps meet the full coordinate costs, since the output has valuation \(5,8,\ge8\) for source grades \(0,1,2\). At 307 use \eqref{eq:allowed}. For the first input at 3 evaluate a pure tensor \(r\otimes u\), and let \(c\) be its auxiliary constant residue on grades zero and one. For each trace-dual original basis element \(b^h\) put \(A=\overline{7\pi^4b^h\nu(r)c}\). In inverse evaluation a grade-zero term of order six contributes in layer two the signed conjugate of \(A\), since \(g(\pi)/\pi\equiv1\bmod\pi\). Its trace is \(\pm\tr A\). A cubic term of order four contributes \(\tr A\) by the relative unramified trace. These are exactly the required last coordinates in \eqref{eq:pair}. The signed groups cancel, and in blocks \(3,4,5\) the cubic entry supplies the outstanding trace with the same label. All other terms are integral individually. Thus the three maps satisfy \eqref{eq:test} after undoing normalization.
\end{proof}

\section{When a heavy row suffices}\label{sec:rows}
In the saturated coordinates of \eqref{eq:lift}, write \(M_i=h_i^{-1}\Lambda_i\). From now on the three weights \(x,y,z\) are normalized unless called physical. Their product is \(R_\sigma=t_\sigma\sigma(\kappa)/\kappa\). Use \(\pi_3=t-2,\ \pi_7=s-2\). A heavy row consists of an injection of the 21 relative states of the heavy source into the 189 slots, equipped with labels and exact global factors. Each of its nine partial maps must satisfy all three inclusions, with zero outside the specified slots.
\begin{prop}[The two cones]\label{pr:cone}
If both local profiles lie in their cones, every pair in Theorem~\ref{th:pairs} satisfying the colons passes the common test. If both local orders have nontrivial idempotents the converse holds.
\end{prop}
\begin{proof}
Reserve six ordinary whole transfers \(1\to0\) by a nonzero auxiliary translation \(\delta\), original label zero, in blocks 0 through 5. Use the heavy cubic sources in blocks 6 through 8 and one \(A,B'\) per target block. The residual capacities \(24,72,18\) are filled by cyclic ordinary arrows from grades \(2,0,1\), respectively. All these choices are allowed by \eqref{eq:allowed}. On cyclic edges take \(x=y=\prod_{p=3,7}\pi_p^{L_{p,j}}\), and always take \(z=R_\sigma/(xy)\). The cone inequalities pay for both source costs and the target cost. On whole transfers take \(x=y=g(a)\) at source embedding \(g\), where \(a=\prod_{p=3,7}\pi_p^{m_{p,1}}\). On these nonic components with original label zero use \(h_1=h_2=1,\ h_3=\kappa^{-1}\). The physical output weight is \(z_s\kappa_s/\sigma(\kappa)_s=D^3\alpha/g(a)^2\). Before splitting this sends \(u_0\mapsto a\delta(u_0)\) on either input. The physical output has auxiliary map \(u_1\mapsto\delta^{-1}(D^3a^{-2}u_1)\) and original multiplier \(\alpha\). These images lie in the isolated conductor ideals because \(2m_{p,1}+m_{p,0}\le B_p\), by \eqref{eq:depth}. At 307 use the normalized comparison. Necessity follows from the idempotent argument in Section~\ref{sec:conductor}.
\end{proof}
For instance \(C=(\Z+3R)\times R\times\OO_{F_9}\) and \(I=J=C\) have \(L_3=(7,4,4)\), \(L_7=(2,2,0)\). Both cones hold but the first component of \(63S^\vee\) has depth two at 3 and is not contained in \(\Z_3+3R_3\). Thus the trace interval is strictly sufficient.
\begin{thm}[Row extension]\label{th:row}
For \(F_9,F_{63a},F_{63b}\) every heavy row extends to a witness. In all four algebras the existence of a heavy row is decided by 910 block tests followed by a covering test with at most 4096 states.
\end{thm}
\begin{proof}
Index a target block by the unique grade-one source \(g\) it receives. Acting by a Galois element on the original source alone translates the source slot and label together and preserves the partial integral test. Normalize \(g=0\). The two \(A\) targets allow \(10^2-9=91\) choices including vacancies and excluding repeated sources. The cubic arrow allows \(1+3\cdot3=10\) choices. The numbers at sizes \(1,2,3,4\) are \(1,27,234,648\). Check each type by \eqref{eq:units} on its active coordinates by projecting the full domain lattice onto them. Extend the image by zero, testing membership in the intersection of the full range lattice with its coordinate support. Translate back. Starting at the empty subset of the twelve remaining sources, for each \(g\) adjoin the consumed subset of any passing type disjoint from the current set. A full set at the end is equivalent to a heavy row, since distinct blocks have disjoint targets and the factors live on distinct components of \(\A\).
For the extension use the local refinements in Appendix~\ref{app:sieve}, which require only the heavy row. At 3 we have \(L_j\le8\). At 7 there is either the cone or the exceptional hyperplane described there. Let \(\eta=g_2\) generate inertia at 3. Make two ordinary copies of the heavy row, conjugating both ends by \(\eta,2\eta\) respectively on the original field. For a shift \(h\) postmultiply the output by \(m\alpha/h(\alpha)\in R\). This corrects the product exactly. The two \(A\) targets lie in different inertia orbits, and \(\eta\) acts freely on the cubic slots. Thus the copies are disjoint and exhaust the cubic targets.
Use the six whole transfers of Proposition~\ref{pr:cone} to the blocks lacking a cubic arrow. Pair the six remaining cubic source orbits with the six free grade-zero target orbits and the eighteen grade-zero source orbits with the eighteen free grade-one orbits, in cyclic order with original label zero. These cyclic triples are allowed by \eqref{eq:allowed}. At 3 the unramified cubic \(U=\Q_3(s)\) and the ramified \(F\otimes\Q_3\) give \(O_U\otimes_{\Z_3}\OO_{F\otimes\Q_3}=O_3\). Consequently \(O_3\otimes_{\Z_3}O_3\) is a product of three copies of \(O_3\otimes_{\Z_3}\OO_{F\otimes\Q_3}\) indexed by the inertia orbits. The transfers on triples thus identify the maximal evaluation lattices. Choose the cubic saturation generators coherently as \(\xi,\eta\xi,\eta^2\xi\) for a generator of the extended ideal. These and their inverses are evaluations of local units in the indicated factor, as is the corresponding \(\kappa\). Hence the normalized lattices lie between the maximal evaluation and nine times it at 3.
Take \(x=y=\pi_3^6\pi_7^d\) on each triple and \(z\) the exact quotient. All three maps gain the factor nine at 3, and changes by units congruent to 1 modulo \(\pi_3^2\) preserve this test since individual changes have valuation at least eight. In the 7-cone take \(d=L_{7,j}\). In the exceptional case take \(d=3\). The three residual column products in Appendix~\ref{app:sieve} have ratios \(r^6,r^{48}\) to the first by Frobenius, and each input's ratios are sixth powers. In \(\F_{343}^\times\) let \(D_6\) be the sixth powers. The 14 pairs \((\log u,\log(-1-u))\) for \(u,-1-u\in D_6\) have threefold sum containing every \((6l,48l)\) modulo 342, checked by taking \(u=(2-t)^{6a},\ 0\le a<57\). Thus keep the first column and impose zero row sums. The global unit \((s-g_2(t))/(s-t)\) reduces to \((2-t)^6\) at 7 and to 1 modulo \(\pi_3^2\). Its powers realize the two input adjustments. Exact division forces the third. This completes the extension using one set of global multipliers.
\end{proof}

\section{Counting the actual orbits}\label{sec:count}
\subsection{A bounded formula}
Let \(f=63\) in this section, \(\mathcal R=S/fS\), \(U=\im(S^\times\to\mathcal R^\times)\). Take unital subrings \(T\subseteq\mathcal R\), with inverse images \(C\), and saturation representatives \(A_a,A_b\) prime to \(f\cdot307\) as in Appendix~\ref{app:field}. Their reductions identify with \(\mathcal R\). Let \(\mathcal P(T)\) consist of additive pairs \(V,W\subseteq\mathcal R\) generating the unit ideal separately, with both multipliers \(T\) and \((VW:V)=W,\ (VW:W)=V\). For their inverse images in \(A_a,A_b\), form the output by \eqref{eq:colons} and let \(\Xi\) be the Boolean result of \eqref{eq:test}.
\begin{thm}\label{th:formula}
With both orientations \(e=b_0+P\ne P\) included once,
\begin{equation}\label{eq:count}
\Na=\sum_F\sum_e\sum_{a,b}\sum_T
\frac{|U\cap T^\times|^2}{|U|^2}
\sum_{(V,W)\in\mathcal P(T)}\Xi(F,e,a,b,T,V,W).
\end{equation}
Every index and test in this expression has a finite bound.
\end{thm}
\begin{proof}
The product contains \(f A_a J=f A_a A_b\) because \(SJ=A_b\). Any \(xI\subseteq IJ\) forces \(xA_a\subseteq A_a A_b\), so \(x\in A_b\). Thus the product and both colons are full inverse images at the same modulus. A unit preserving a residue subgroup lies in its multiplier, and so does its inverse by finiteness. Thus \((U\cap T^\times)^2\) is the exact stabilizer and \(\Xi\) is constant on orbits. Apply Theorem~\ref{th:pairs}.
At \(p^d=9,7\) enumerate upper triangular column Hermite matrices with diagonal \(p^{d_i}\), \(0\le d_i\le d\), entries above the diagonal between 0 and \(p^{d_i}-1\) in row \(i\), and inverse integral after multiplication by \(p^d\). This lists exactly the subgroups. For the output one can intersect \(\q\) with \(C\) and solve a colon, keeping its congruences away from 307. Replacing it by \(\kappa^{-1}IJ\) generally changes them.
Now \(63^2O\subseteq M_i\subseteq O\) by applying trace splitting to \(A_i\) and using \(63A_i\subseteq I_i\). There are \(189!\,9^{189}\) automorphisms. On a normalized row split the valuations of \(R_\sigma\) at \(\pi_3,\pi_7,\beta_a\) into three nonnegative integers, rejecting negative budgets. These budgets are \(18,9\) and \eqref{eq:allowed}, the latter at most 81. Thus there are at most \((190\cdot55)^{189}3403^{1701}\) allocations. Use the prime generators to realize the first two ideals, divide exactly for the third and use \eqref{eq:units} modulo \(63^2O\). Generate the actual finite image by multiplication until stationary. This proves the asserted bound.
\end{proof}
\subsection{Weak pairs and Picard weights}
A weak class fixes scalar isomorphism at every completion. For a proper ideal \(I\) the classes of its weak type form a torsor under \(\Pic(C)\). Indeed if \(J_p=u_p I_p\) then \((J:I)_p=u_p C_p\), so \((J:I)\) is invertible and carries \(I\) to \(J\). The same calculation recovers the acting ideal, proving freeness. For two inputs the actions are independent. Thus there are \(h(C)^2\) lifts per weak pair before testing \(\Xi\), where
\begin{equation}\label{eq:pic}
h(C)=h(S)\,[\mathcal R^\times:U T^\times].
\end{equation}
Indeed an invertible class above a fixed saturation is locally principal, giving a residue generator modulo changes by \(T^\times\) and global scalars. Conversely take the inverse image of that generated module. This proves \eqref{eq:pic} and implements the weight even when an ideal in the pair is noninvertible. Only in a region with uniform realization may one use the whole square unconditionally.
For example let \(K,L\) be the relation lattices on a common generator list for the images at 3 and 7. The joint image has order \(\det K\det L/[\Z^r:K+L]\) by the intersection formula, using absolute determinants. At the precisions \((\pi_3^2,\pi_7)\) of \(E\) its precise description is as follows. For \(r=\xi_3^n(1+u\pi_3)\), \(\xi_3=s-2\bmod\pi_3\), \(\xi_7=2-t\bmod\pi_7\), put
\begin{equation}\label{eq:theta}
\rho(r)\equiv n\bmod2,\quad\rho(r)\equiv-\tr(u)\bmod3,\qquad
\Theta(r,a)=\log_{\xi_7}a-\rho(r)\bmod6 .
\end{equation}
The image is \(\ker\Theta\). Each generator of Appendix~\ref{app:field} has zero character by substitution. The three \(g_1^i(s)-t\) generate all 702 first entries, since the exponents are \(9^i\) and the three derivatives \(-\xi_3^{-9^i}\) span \(\F_{27}\) over \(\F_3\). The ratio \((s-g_2(t))/(s-t)\) gives the remaining 57 choices. This coupling explains why separate local solutions can give the wrong weight.
\subsection{Two checks on the normalization}\label{sec:checks}
By Proposition~\ref{pr:trace} the maximal orders give exactly \(2(1+1+9+9)=40\) classes. For the entire trace interval the local order counts at 3 and 7, in field order, are
\begin{equation}\label{eq:orders}
(128466688,13),\quad(2180620,42),\quad(2180620,13),\quad(2180620,13).
\end{equation}
To verify, partition the three residue coordinates into diagonal blocks. On each block choose common degree \(d\) dividing all residue degrees, with \(d^{b-1}\) Frobenius twists on \(b\) coordinates. At 7 there is no radical. At 3 sum the Gaussian binomials of all dimensions in the radical of dimension \(\sum f_i/d\) over \(\F_{3^d}\) on each block, where \(f_i\) are the residue degrees. In the unramified cubic block containing the length-two Witt factor subtract one from this dimension for the compulsory line over the coefficient field generated by 3. Indeed lifting residues by sufficiently iterated powers gives the unique multiplicative representatives on nonzero coordinates, and their additive carries lie in this line. Conversely each submodule containing it works. Multiply over blocks and sum over partitions.
To reconstruct an order, lift the chosen residue algebra bases and radical generators in the integral coordinates of Appendix~\ref{app:field}. Adjoin the conductor ideals, combine at 3 and 7 by the Chinese remainder theorem and take column Hermite form. This gives a single integer basis at a specified partition, twist and subspace without traversing the remaining orders. Thus taking \(I=J=C\) gives \(3636698208\) classes. Choosing one invertible lift of each saturation class over each order gives \(4543836128\). At the orders maximal away from 7 with diagonal prime-field residue at 7 the weak single-ideal counts \(w\) are \(287368,29186628206,287368,287368\), with \(h(C)=1,3,3,3\). One can recover \(w\) by enumerating residue subspaces with nonzero projections, removing those stable by larger subalgebras by descending inclusion, then dividing by \(|(S_7/\mathrm{rad}\,S_7)^\times|/6\) with the quotient taken locally. The Picard values follow from \eqref{eq:pic}. Hence the four global single-ideal counts are \(287368,87559884618,862104,862104\).
Here \(II^\vee=C^\vee\) by dualizing \((I:I)=C\). Thus the weak families \((I,C),(C,I),(I,I^\vee)\) have union \(3w-3\), with singleton pairwise intersections and empty triple intersection. Indeed the dual of the diagonal order has residue hyperplane of dimension \(\sum f_i-1>1\) after scaling, so is nonprincipal. The global sum \(2\sum(3w-3)h(C)^2=1576110682908\) meets the selected lifts in 40 classes at these nonmaximal orders. The union has \(1580654518996\) classes. It misses, for instance, the \(F_7\) pair at 7 with residue spaces spanned by 1 and respectively \((t,t^2,1),(t^2,t+1,2)\), maximal elsewhere. Reducing \(t^3=3t-1\) gives dimensions \(2,2,4\) for inputs and product, scalar multipliers and colon dimensions \(2,2\). Its polar dimensions \(2,2,3\) exclude every principal axis.
\subsection{A sharp bound for the scalar lifts}\label{sec:108}
\begin{prop}\label{pr:108}
For every order occurring in the equality problem, \(h(C)\mid108\). All four fields admit equality. Thus for a fixed ordered pair of local weak classes there are at most \(11664\) global scalar lifts per orientation before the common test.
\end{prop}
\begin{proof}
We describe the finite index computation explicitly. Use the generators of Appendix~\ref{app:field}, starting with \(-1\) in each factor and omitting \(\epsilon_{22}\) in each nonic. Thus exponents are columns of length 21. For \(p=3,7\) put \(J=\mathrm{rad}(S_p)\), \(C_j=C_p+J^j\), and let \(\Gamma_j\) be the preimage of \(C_j^\times\). The first preimage uses the residue block conditions. In a block of degree \(d\) and relative Frobenius powers \(t_i\), its allowed log vectors are spanned by the column of entries \(p^{t_i}(p^{f_i}-1)/(p^d-1)\), modulo \(p^{f_i}-1\). Use residue bases \(s-2,-1\) at 3 and \(2-t,3\) at 7 for cubic and prime residues respectively. From \(j\) to \(j+1\) take the additive kernel on \(\Gamma_j\) of
\begin{equation}\label{eq:liftunit}
 x\longmapsto u(x)^{p^3-1}-1\bmod C_{j+1},
\end{equation}
where \(u(x)\) is the unit word. Indeed products of two differences belong to \(C_{j+1}\). Writing \(u=c+y\) with \(y\in J^j,\ c\in C_p^\times\), the linear coefficient of \(y\) is a unit of \(C_p\). This proves the kernel assertion including at mixed characteristic. Intersect the two terminal lattices in the same exponent group to obtain \(\Gamma\). Formula \eqref{eq:pic} becomes
\begin{equation}\label{eq:detpic}
 h(C)=\frac{h(S)}{[\Z^{21}:\Gamma]}
 \prod_{p=3,7}[S_p:C_p]\frac{\prod_i(1-p^{-f_i})}{\prod_B(1-p^{-d_B})},
\end{equation}
by counting nonzero residues and then the whole radical. Here \(f_i\) are residue degrees at the prime in question.
For depth strings in the individual uniformizers let \(D(m,n)\) be the sum of the integer scalars and the product conductor ideal with those exponents at 3 and 7. By Section~\ref{sec:conductor} and Appendix~\ref{app:sieve} each candidate contains one order in this list. The last two columns give the local maximal units modulo global units for each factor at the combined precisions, and the common scalar image order.
\begin{equation}\label{eq:boxes}
\begin{array}{c|cc|cc}
 F_7&442&222&(6,6,18)&6\\
 F_7&251&222&(6,54,2)&6\\
 F_9&444&221&(6,6,18)&6\\
 F_{63a},F_{63b}&444&222&(6,6,6)&6
\end{array}
\end{equation}
For verification use \eqref{eq:liftunit} to the indicated depths, first with target 1 for unit relations, then with the scalar residue column and scalar lifts. This takes at most five transitions. The product of the three entries times \(h(S)\) divided by six is 108 in each row. Inclusion gives a surjection of the residue quotients. The same computation for \(D(222,111)\) gives 108 in every field, and Proposition~\ref{pr:trace} applies.
\end{proof}
For explicit representatives in \eqref{eq:boxes} use \(-1\) at 3 and \((2-t)^2\) at 7 on each of the two nonic factors, independently. For the first two rows add \(1+3s\) in the cubic factor at 3 or \(1+\pi_3^4s\) in the second nonic factor at 3, respectively. For \(F_9\) add \((2-t)^2\) in the cubic factor at 7. Unmentioned components are 1. Exponents modulo two on signs and modulo three otherwise suffice. Appending these columns in the preimage calculation makes the residual index one. Reduce to the first representative for any larger order.
As a check at higher precision set \(n=3^{16}7^8\) or \(3^{18}7^9\). Starting from the five residue exponent rows
\begin{equation}
\begin{array}{c|cc}
 &3&7\\\hline
 E&(13,1,1,1,9,9,9,3,3)&(171,1,7,49,1,7,49,1,7)\\
 F_7&(13,10,12)&(3,2,2)\\ F_9&(1,1,1)&(171,21,147)\\
 F_{63a}&(1,1,1)&(3,1,1)\\ F_{63b}&(1,0,0)&(3,2,2)
\end{array}
\end{equation}
take successive kernels of \(u(x)-1\bmod J^{j+1}\) on relations modulo \(J^j\), ending at \(j=e_pv_p(n)\) with ramification index \(e_p\). Smith reduction on the intersection gives the invariant factors of the joint images in the same order,
\begin{equation}\label{eq:large}\begin{gathered}
 (n/147,n/21,n,n,n,n,n,494n),\qquad (n/3,26n/3),\\
 (n/49,266n/49),\qquad(n,2n),\qquad(n,2n).
\end{gathered}\end{equation}
The indices in the products of projected images are \(18,6,6,6,6\), hence \(1944\) on \(B\). These are joint image checks at the moduli supplied by Appendix~\ref{app:data}. The smaller bounds in Theorem~\ref{th:formula} suffice for the count.
The same computation gives \eqref{eq:large} for \(n=1323,3969\). For \(n=63\) replace the first two factors of \(E\) by \(3,3\) and the two factors of \(F_9\) by \(9,342\). The projection indices remain unchanged.
\subsection{Invertible pairs in the two cones}\label{sec:both}
Restrict to Proposition~\ref{pr:cone} with both inputs invertible. There is one weak pair per order. The table gives the number of orders and the sum of \(h(C)^2\), first on the trace interval and then on the two cones together. The last row is per field.
\begin{equation}\label{eq:both}
\begin{array}{c|rr|rr}
 &\#&\sum h^2&\#&\sum h^2\\\hline
 F_7&1670066944&15484270196&1670762067&15488581184\\
 F_9&91586040&2431559856&344776382&2745412950\\
 F_{63a},F_{63b}&28348060&1621150920&28367677&1621796679
\end{array}
\end{equation}
Including the two orientations gives \(42955174984\) classes. This subtotal overlaps the previous checks.
Here are details of the sum. By \eqref{eq:depth} the bounds at 3 in the first row are \(222,131,301,140,050\) and in the other rows \(222,013,130,301\), in individual uniformizers. At 7 take \(111\), also \(020\) for \(F_9\). Assign each order to its first bound in the list. Use the residue partitions in Section~\ref{sec:checks}, requiring a separate full field at a zero digit. For a block of coefficient degree \(d\) list echelon bases for the successive radical spaces over \(\F_{p^d}\). Lift pivots in increasing depth, taking coefficients in later layers modulo their pivot spans. Include the coefficient ring and retain precisely the lifts closed under addition and multiplication. More explicitly, require the multiple by \(p\) of every lifted additive generator and all pairwise products to reduce to zero by successive pivot subtraction. This gives unique subgroups by digit reduction and tests all carries, including at depths four and five. Reject a lift if it contains all the final layer in the coordinate distinguishing the new bound. Evaluate \eqref{eq:detpic} on each retained lift.
For an economical check of the trace columns let \(v_B\) denote the indicator of a residue block at either prime, and \(n=3,3,2,2\) in field order. Let \(W\) be the first radical space at 3 and let \(L\) take twice the trace on the two nonic coordinates. Append the trace of the coefficient of 3 in \(F_7\), or a zero in \(F_9\). Then \(h(C)=h(S)2^{\delta_2}3^{\delta_3}\), where
\begin{equation}\begin{aligned}
 \delta_2&=3-\dim_{\F_2}\langle v_B:B\text{ at either prime}\rangle,\\
 \delta_3&=n-\dim_{\F_3}\langle L(W),v_B|_{[1,n]}:B\text{ of degree three at }7\rangle.
\end{aligned}\end{equation}
Indeed the parity characters at the two primes agree on each global unit. On the nonic factors use \eqref{eq:theta}. On the third factor after dividing by scalar units at 7 the extra ternary character is respectively the trace above, the residue exponent at 7 modulo three, or zero for either mixed field. Substitution of \eqref{eq:gens} and the index calculation \eqref{eq:liftunit} give these characters, of remaining ternary orders \(3,3,1,1\). A cubic residue block at 7 contributes its indicator, since Frobenius acts trivially modulo three on exponents. To sum without listing \(W\), fix an upper space \(P\subseteq\F_3^n\) containing the forced images. Require \(L(W)\subseteq P\). In each block reduce the linear equations from \(P^\perp\) on the free radical coordinates, imposing them on every coefficient-field multiple. This gives a coefficient subspace by trace nondegeneracy. Sum Gaussian binomials there, multiply over blocks and subtract the results for strict subspaces in increasing dimension. This needs at most 28 choices of \(P\).

\section{The local pair calculation}\label{sec:polar}
\subsection{Polar triples}
Reduce modulo the actual conductor \(\ffr\) by Section~\ref{sec:conductor}. Drop maximal factors. Write \(L\) for this finite ring. Fix an additive character \(\chi:L\to\Q/\Z\) nontrivial on each socle, and write \({}^\perp\) for the annihilator under \(\chi(xy)\). The pairing is perfect since every nonzero ideal contains a simple socle. For fields or equal-characteristic truncated polynomials take the field trace of the last coefficient divided by \(p\), and for a length-two Witt ring the unramified trace divided by \(p^2\). Add the characters. In general choose a nontrivial character on each socle and extend additively.
\begin{lem}\label{le:polar}
The required local weak pairs correspond to triples of additive subgroups with nonzero residue projections to each factor satisfying
\begin{equation}\label{eq:tight}
 U_j U_k=U_i^\perp\qquad (\{i,j,k\}=\{1,2,3\})
\end{equation}
modulo unit triples of product one. The common multiplier has zero conductor in \(L\).
\end{lem}
\begin{proof}
Take \(U_3=(U_1U_2)^\perp\). The two other equations are the duals of the colons. Failure of saturation on the third axis would put a socle in the product, contrary to its exact conductor. Conversely a socle in the multiplier would put it in the product by saturation and kill the corresponding third projection. A scalar stabilizing one axis preserves its orthogonal, hence by the other two identities also the two other axes. The scalar on the third is forced by duality.
\end{proof}
\subsection{A simultaneous rank formula}\label{sec:lifts}
Suppose all lengths are at most two. Use \(k=\F_p\), write the residue algebra as \(N\times S_0\) on the length-two and length-one supports, with projections \(\pi,\sigma\). The radical is \(N\), of square zero. Put \(P_i=\bar U_i,\ Q_i=U_i\cap N\). With trace duality in \(N\), \eqref{eq:tight} forces
\begin{equation}\label{eq:nil}
 M_i=\pi(P_jP_k),\quad Q_i=M_i^\perp,\quad
 W=(Q_i:\pi P_i)=(\pi(P_1P_2P_3))^\perp .
\end{equation}
Indeed the last space is exactly the multiplier radical. In a Witt factor \(w\), additivity imposes \(e_w\in W\), since \(p\) maps residues to \(e_wP_i\). The three projected dimensions are 111 or a permutation of 112. In a cubic field the product of two spaces of positive dimensions \(a,b\) has dimension \(\min(3,a+b-1)\). For two planes, equality of the two line translates of one plane would make it stable under a field generator. This proves the only nontrivial case. Lift the two Witt lines first. Correct lifts of the remaining basis by multiples of \(p\) so each triple trace vanishes modulo \(p^2\), possible by perfect residue duality. Carries lie in \(Q_i\). All remaining choices are maps \(\lambda_i:P_i\to N/Q_i=M_i^*\).
\begin{prop}\label{pr:ranks}
Put \(J_i=\ker(P_j\otimes P_k\to N\times S_0)\) under multiplication, and
\begin{equation}
 H_i=(M_k:\pi P_j)\cap(M_j:\pi P_k),\qquad D_i=H_i/\pi P_i .
\end{equation}
For actual residues take \(\theta\) equal to the sum of the shallow traces. Then \eqref{eq:tight} holds exactly when the following equations hold and all three \(R_i:D_i\to J_i^*\) are injective.
\begin{equation}\label{eq:rank}\begin{aligned}
 0&=\sum_{\rm cyc}\lambda_i(x_i)(\pi(x_jx_k))+\theta(\sigma(x_1x_2x_3)),\quad x_i\in P_i,\\
 \dim(P_jP_k)&=\dim M_i+\dim S_0-\dim(P_i\cap S_0),\\
 R_i(v)(\textstyle\sum y\otimes z)&=\textstyle\sum[\lambda_j(y)(v\pi z)+\lambda_k(z)(v\pi y)] .
\end{aligned}\end{equation}
\end{prop}
\begin{proof}
The first line is precisely inclusion. The deep projection \(v\) of an element of \((U_jU_k)^\perp\) must be in \(H_i\) by pairing against one radical entry. At the Witt place multiplication by the opposite line puts \(v_w\) in \(P_{i,w}\), so the chosen sections apply. The unknown radical and shallow entries realize every functional on the full residue product \(P_jP_k\). Thus the obstruction to solving is the displayed restriction to \(J_i\), zero on \(\pi P_i\). A soluble fibre has logarithmic size \(\dim N+\dim S_0-\dim(P_jP_k)\) to base \(p\). Its subfibre from \(U_i\) has size exponent \(\dim N-\dim M_i+\dim(P_i\cap S_0)\). Comparing the projections and then these sizes proves the assertion.
\end{proof}
For counting, choose unit orbits of each \(P_i\) independently. There is a unit by the bound of three on the number of proper coordinate kernels over \(k\). Normalize to contain 1 and keep the first echelon form among \(u^{-1}P_i\) for units \(u\in P_i\). Write \(s_i\) for the residue stabilizer orders. For the product \(\tau\) of the three rescalings absorb opposite deep scalars in \(\lambda_i\), and vary \(\theta\) through the shallow trace forms weighted by \(\tau_{S_0}\), requiring nonzero restriction on every factor. Compute \(W\) with the product multiplied by \(\tau_N\).
Let \(\V\) be the kernel of the first equation with variable \(\theta\). Include the nonzero tests as injections from \(k\). On each test domain take all subspaces \(B_i\), \(u_i=\dim B_i\), and let \(r(\mathbf B)\) be the combined rank on \(\V\) of requiring vanishing on those subspaces. For each allowed \(\tau_N\) the scalar reference mass is
\begin{equation}\label{eq:mobius}
 \frac{(p-1)^2p^{-2(\dim N-\dim W)}}{s_1s_2s_3}
 \sum_{\mathbf B} p^{\dim\V-r(\mathbf B)}\prod_i(-1)^{u_i}p^{\binom{u_i}{2}} .
\end{equation}
Indeed subspace inversion kills precisely the nonzero kernels. The radical action has kernel \(W\) on each input. There are \(|(N\times S_0)^\times|^2\) triples of scalars with fixed product and each actual projection occurs \(s_1s_2s_3\) times. Divide by the orbit size for scalar reduction. For example, the numbers of projection representatives by dimension for \(\F_{27}^2\) and \(\F_{27}^2\times\F_3\) are respectively \(1,33,104,35,3,1\) and \(1,132,1341,1414,174,6,1\). Any sorting of axes must be undone by \(6/\prod m_i!\) for multiplicities \(m_i\).
For a support \(X\) let \(A(X)\) be this mass, including split triples. The connected mass is
\begin{equation}\label{eq:part}
 \sum_{\mathcal P\vdash X}
 \frac{(-1)^{b-1}(b-1)!}{(p-1)^{2(b-1)}}\prod_{Y\in\mathcal P} A(Y),
 \qquad b=|\mathcal P|.
\end{equation}
Indeed the partition idempotents impose independent block triples. Reference stabilizers account for the denominator and partition inversion for the numerator. Subtract connected cubic coefficient masses with all relative twists, divided by \((p^2+p+1)^2\), to isolate prime-field reduction. The coefficient lifts are forced by \(X^{p^d}=X\). At a deep Witt place cubic reduction would give the whole socle by multiplication by \(p\), which is impossible. These operations can keep the radical or its trace image as an index, using direct sums at the product step.

\section{Six scalar orders at 3}\label{sec:cores}
Write \(k=\F_3,\ K=\F_{27}\) locally. Denote the two nonic components by \(E,E\), a ramified cubic by \(R\) and the unramified cubic by \(W\) in strings of roles. Following such a string, the digits give lengths in the components' \emph{own} uniformizers, in contrast to the valuation in \eqref{eq:depth}. Use sans serif letters for weak ordered-pair counts. Take the connected order of scalar reduction with zero radical except for the compulsory \(ke_w\) in a deep Witt factor. These requirements determine an actual order by the coefficient lifts.
\begin{table}\centering\smalltab
\caption{Scalar orders and their single-ideal counts \(n\).}\label{tb:cores}
\begin{tabular}{ccrr}\toprule
&Ring&\(n\)&Weak pairs\\\midrule
\(\mathsf A\)&EER221&879217209145676&1528748843405015223\\
\(\mathsf B\)&EER222&487907247782325992&\(\ge86349129634885734867\)\\
\(\mathsf C\)&EEW121&1906771919984&1647123798193770\\
\(\mathsf D\)&EEW212&5459022248896&7847935358190987\\
\(\mathsf E\)&EEW221&324384376377151816924&\(\text{open}\)\\
\(\mathsf F\)&EEW222&935483465430645094392&\(\text{open}\)\\
\bottomrule\end{tabular}\end{table}
\subsection{Subproducts and principal axes}
For the complete pair entries of Table~\ref{tb:cores}, apply \eqref{eq:mobius}--\eqref{eq:part} with \(\tau_N\pi(P_1P_2P_3)=W^\perp\) for the specified radical. For a single ideal, loop instead over deep projections \(X\) and radical annihilators \(Y\) with \(XY=W^\perp\). In shallow dimension \(s\), choosing the pure shallow part of dimension \(i\), a graph to its quotient and the radical lift gives
\begin{equation}
 \frac{2\cdot3^{\dim W}}{|L^\times|}
 \sum_{i=0}^s \genfrac[]{0pt}{}{s}{i}_3\,3^{a(s-i)+(a+i)b},
 \qquad a=\dim X,\quad b=\dim Y .
\end{equation}
Here \(\genfrac[]{0pt}{}{s}{i}_q\) counts \(i\)-spaces. One may allow missing shallow projections before inversion since they give an idempotent. Use single powers of the stabilizer ratios in both corrections. A specified principal axis gives \(n\) choices by duality as in Section~\ref{sec:checks}. The three families have union \(3n-3\), since the polar of the order is longer than the order.
There is a useful reduction for proper products. After normalizing to contain 1, every pair product lies in the triple product. If a cubic projection of the latter has dimension one or two, the ranks are 111 or 211 up to order. Scale the two lines to \(k\) with product-one scalars. The other projection is a line or plane. Of the 13 lines one contains 1, of the 13 planes four do. This gives the splits \(1+12,4+9\) for the marked trace coordinate by trace duality. For planes retain the three positions. In a Witt line the corresponding split is \(1+3\) among lines of \(\Delta=\ker\tr_{K/k}\). For instance the full ordinary product with a deficient Witt line transfers one copy of \(\mathsf B\) to trace zero and three to the last channel. With one deficient ordinary plane in EEW221, each choice of deficient coordinate gives \(4\mathsf D\) to the invisible channel and \(9\mathsf D\) to its visible channel. Require the other coordinate full in the second pass to prevent overlap. These transfers preserve the product and lift tests, since only scalar multiples of elements in the remaining line or plane occur. The \(13^2\) line choices cancel the normalization \(26^2/4\).
\subsection{The last coordinate}\label{sec:last}
For a splitting into two rings project each axis to both factors. The pure subgroup on either side is the annihilator of the product of the other two projections there. The two projection quotients by their pure subgroups are identified by the graph of the axis. Their trilinear forms must cancel. Conversely form the three graphs over all identifications and impose the three product dimensions in \eqref{eq:tight}. This last step is essential. Equivalently on either factor take the space of slices on the other two projections annihilating their pure subgroups, arising from arbitrary elements of that factor. Their intersection after transport and sign must equal precisely the slices of the projected axis. Indeed the two possible representatives of a cancelling slice differ by pure elements. This proves both tests.
At a last field \(K\), of \(27^3\) triples of nonzero subspaces, 6839 satisfy the pure containments, in 47 product-one orbits. Quotient ranks 111 arise from projections 113 and 122 with 169 and 676 choices per placement. In the latter case choose the line and one plane, then one of the four planes through their product annihilator. The slice spaces have dimension one, giving factor \(4\cdot3(169+676)/26^2=15\) relative to a shallow \(k\). The full contribution in \(\mathsf E\) is \(15\mathsf A\). For each specified principal position its projection must be a line, leaving two placements of weight one and one of weight four. Thus the principal overlap is \(18n_{\mathsf A}-3\).
In \(\mathsf F\) the full deep product forces ranks 211. Normalize to \(\Delta,k,k\) and divide by the mandatory pure radicals \(3\Delta,3k,3k\). In coordinates \((x,s),(a,u),(b,v)\) of \(\Delta\oplus k,k\oplus\Delta^*,k\oplus\Delta^*\) the pairing becomes
\begin{equation}\label{eq:witt}
 sab+b\,u(x)+a\,v(x).
\end{equation}
Write \(U,V\) for the two vertical covector spaces and \(\ell=\dim(U+V)\). Pure containment allows erasing the three shifts by covectors of sum zero. Indeed when the first vertical is absent the sum of shifts must vanish on \((U+V)^\perp\), and when present the first shift is free. For first vertical dimension \(\delta\), the number of shifts is \(3^{4-\dim U-\dim V+(1-\delta)\ell}\). Summing over the 20 possibilities for \((\delta,\dim U,\dim V,\ell)\) with actual incidence multiplicities gives 2680 out of 4840 per placement.
For \(\ell=0\) the plane is pure and one gets \(\mathsf A\) per placement. For \(\ell=1\) take a generator \(c\) of \(U+V\). Sending the entries to \(c(x)+s\epsilon,a+u'\epsilon,b+v'\epsilon\), where \(u=u'c,v=v'c\), gives the dual-number form after removing the pure line. For each of the four lines remove the case with both verticals zero, giving \(\mathsf B-\mathsf A\). These operations preserve the scalar test, since the pure kernel is present in the product and a separate ordinary idempotent acts trivially on the quotients. The plane axis cannot be principal. For either other principal axis the principal condition survives compression. The overlap per placement is \(2n_{\mathsf A}-1+8(n_{\mathsf B}-n_{\mathsf A})\). Here the removed projection line forces the sole full projection onto the plane axis, giving \(n_{\mathsf A}\) per opposite choice. Consequently
\begin{equation}\label{eq:ef}\begin{aligned}
 \mathsf E&=15\mathsf A+973137303221690828604+\mathsf E',\\
 \mathsf F&=12\mathsf B-9\mathsf A+2794756448254924081536+\mathsf F'.
\end{aligned}\end{equation}
The primes exclude principal axes and respectively quotient 111 and \(\ell<2\).
\subsection{A common flag}\label{sec:flags}
Put \(R_0=K[\epsilon]/(\epsilon^2)\times K[\epsilon]/(\epsilon^2)\). For \(\ell=2\) normalize the two ordinary affine fibres above 1 to \(1+V,1+W\) by units. Each contains a unit since two proper affine subspaces cannot cover it. Erase the two covector shifts. Put \(M=V+W+VW,\ X=M^\perp\). Loop over flags
\begin{equation}\label{eq:flag}\begin{gathered}
 X\subseteq B'\subseteq(VW)^\perp,\quad \dim(B'/X)=2,\\
 B'W+X=V^\perp,\qquad B'V+X=W^\perp .
\end{gathered}\end{equation}
Reject if a nonzero \(t\in V\cap\mathrm{rad}(R_0)\) satisfies \(tV\subseteq V\cap(B')^\perp\). Indeed for an isomorphism \(d:B'/X\to\Delta\), the plane graph is \((b,d(b),-\chi_0(b))\) where \(\chi_0\) is the last-coefficient trace to \(k\). On \(V\) the covector is forced by \(h(v)d(b)=-\chi_0(bv)\), and likewise on \(W\). This follows by testing the two scalar generators and then one at a time in \eqref{eq:witt}. After subtraction of the scalar generator a prospective opposite polar must annihilate \(B'W\) and its covector exists exactly on \(X^\perp\). This proves the two equalities. A further nil multiplier must act on the generator by \(t,h(t)\), giving exactly the rejection test.
Use nonzero \(V,W\). For each affine orbit pair count passing flags with weight \(144/(s_Vs_W)\), where \(s_V\) counts units in \(1+V\) preserving \(V\). Indeed the coefficient is \(3\cdot13^2\cdot81\cdot48\cdot36/702^2\), restoring positions, residue choices, shifts, isomorphisms and scalar normalization. Remove split terms by \eqref{eq:part} within the same residue restriction. The two events with one pure opposite scalar have quotient ranks a permutation of 122 and match the six field placements 123 in \(\mathsf E'\). The two plane quotients are perfectly paired, with \(2|\GL_2(k)|=96\) identifications. Both sides have weight \(169\cdot96/26^2=169\cdot81\cdot96\cdot9/702^2=24\) per arrangement. The pure scalar ensures full ordinary image in the kernel of the last product. The two events cannot coincide since \(\ell=2\).
\begin{table}\centering\smalltab
\caption{Disjoint residue restrictions on \((\dim\bar V,\dim\bar W)\).}\label{tb:high}
\begin{tabular}{crrrr}\toprule
&Systems&Positive&\(\mathsf F'\)&Shared with \(\mathsf E'\)\\\midrule
\(\min\ge5\)&12912&1552&225223990133965632&198117729623736\\
\(\{4,6\}\)&70174&3742&281132569839579264&419960112558480\\
\bottomrule\end{tabular}\end{table}
An independent check of the first row is its full/full corner. The lifts of \(V,W\) are graphs. Normalize a unit in the projected flag to 1. The equation on 1 determines the opposite bilinear form from a form \(f\) and a trace vector \(a\). For every other projected \(c\), the commutator of the operator of \(f\) with multiplication by \(c\) is a multiplication operator. It vanishes by applying the commutator to the separable minimal polynomial of \(c\). Thus \(f\) is balanced over a subalgebra \(L_f\subset K^2\). With \(u,v\) the trace vectors of \(f(1,-),f(-,1)\), the projected \(X\) is \(L_f\cap\operatorname{Ann}(u,v+a)\). This ideal must vanish or it gives an idempotent. The possible algebras containing a plane are \(K^2,K\times k,k\times K\), the three Frobenius graphs and \(k^2\). For fixed \(u\), subtracting larger algebras from \(3^{\dim\operatorname{Bil}_L(K^2,k)-6}\) gives 1 for the full algebra and 728 for each mixed algebra or graph, and \(529984\) for \(k^2\). Loop over planes containing a unit up to scaling, retaining their orbit sizes, then the allowed \(u,v+a\). The two counts \(15453571392,39445704\) are already included.
\subsection{A lower bound with incomplete raw mass}
In \(\mathsf B\) the projection dimensions range from one to seven. Of the 84 sorted triples, take the complete sums in 78 and partial sums in \(334,335,344,345,444,445\). Use only one cumulative sum per triple. The raw terms in \eqref{eq:mobius} are nonnegative by their kernel interpretation. The included mass is \(39459659632118525304962809/456976\). For the full disconnected correction the smaller supports \(E,ER,EE\) give
\begin{equation}
 q_E=\frac{128779}{169},\quad q_{ER}=\frac{634528415}{676},\quad
 q_{EE}=\frac{179767923587027160217}{114244}.
\end{equation}
Here \(q_R=1\). By \eqref{eq:part} subtract \((q_{EE}+2q_{ER}q_E)/4-q_E^2/8\), even for the omitted part. The difference is \(172698259269771469733/2\). Taking its ceiling proves the bound in Table~\ref{tb:cores}.

\section{Longer local rings}\label{sec:growth}
\subsection{Common quotients}
At greater depths the following rule keeps both colons. Suppose \(1\in U,V\subset D\) for a subring \(D\) of the conductor algebra. If an ideal \(J\) of \(D\) lies in \(UV\), then \(JV,JU\subset UV\). Thus the colons force \(J\subset U\cap V\). All three spaces are full preimages modulo \(J\), and the ambient colons already lie in \(D\) by testing 1. Conversely a pair of full preimages has the prescribed product since \(1\) belongs to both. This proves descent and ascent for the colons and the multiplier. In the nilpotent cases units lift. A scaling between normalized spaces and its inverse belong to \(D\) by testing 1 in the two directions.
For instance on the four-layer nonic component with an attached \(K\), use uniformizer \(t+1\) or any associate, retaining the scalar carry at level three. The graded radical spaces \(X,Y,Z\subset K\) satisfy \(k\subseteq Z\subsetneq K,\ X^2\subseteq Y,\ XY\subseteq Z\). Keep the graph lifts as well. The socle pairs with the product of the three residues. A line \(Z\) forces two line projections, a plane forces three. Normalize two line axes. If \(X=0\), multiplication by the \(Y\) level forces their derivatives into \((Z:Y)\). The radical is an ideal in this restricted ring and absorbs the carry. When \(Y=0\) the quotient has offsets \((x,e,y,z)\in K^3\oplus K/Z\) from the identity and product
\begin{equation}
 (x,e,y,z)(x',e',y',z')=(0,ee',xx',xy'+x'y\bmod Z).
\end{equation}
If \(X=ak\ne0\), then \(aD_iD_j\subseteq Z\) for opposite derivative spaces containing \(ak\). Choose two with derivative \(ak\), as forced by the cubic product dimensions and \(D_iY\subseteq Z\). In the ring generated additively by the scalars, the radical, the second layer \(a^{-1}Z\), the full top and the attached field, reduction by the radical leaves a square-zero part of dimension \(3-\dim Y\). Restore three positions for line \(Z\) or for \(X\ne0,\dim Z=2,\dim Y=1\), one otherwise. These computations give 46553 orders in the mixed four-layer sector and \(11403979445178857901820992\) classes with ordinary 7. For the three-layer nonic component the scalar order with one attached field has \(1575816292516416\) weak pairs. The line-socle order with two attached fields gives \(6936893267373579\) per specified type.
\subsection{A short growth inequality}
\begin{lem}\label{le:growth}
Let \(1\in U,V\) in a finite-dimensional commutative algebra, \(W=UV,\ (V:V)=(W:W)=C\subseteq U\). If \(r=\dim(W/V)\le3\), then \(\dim(U/C)\le r\).
\end{lem}
\begin{proof}
Write \(X=U/C,\ R=W/V\). For \(v\in V,\ \rho\in(A/W)^*\) with \(A\) the ambient algebra, use
\begin{equation}\label{eq:dh}
 D_v(x)=xv\bmod V,\quad H_\rho(x)(w\bmod V)=\rho(xw),
 \qquad H(x)D(y)=H(y)D(x).
\end{equation}
The two families each have zero common kernel and the \(D\)-images span \(R\). Pass to an infinite field by extension. For a maximum-rank \(D\) of rank \(s\), put \(F=\ker D,\ E=\im D\). Every \(D'\) sends \(F\) to \(E\) by the linear terms in the size \(s+1\) minors of \(D+tD'\), while \(H(F)\subseteq E^\perp\) by symmetry. For \(s=r\) this gives \(F=0\). For \(s=r-1>0\) choose \(D'\) with image outside \(E\) in some direction. It injects \(F\) into \(E\), since every \(H\) kills \(F\cap\ker D'\). Hence \(\dim F\le s-1\) and \(\dim X\le 2s-1\le r\). For \(s=1,r=3\), rank-one maps with different images have the same kernel by addition. Comparing every nonzero map with two such maps finishes the proof. Rank zero is immediate.
\end{proof}
In a tight triple of sorted dimensions \(a,b,c\) in dimension \(n\le15\), with units on all axes, \(a+b+c\le n+\dim C\). Indeed apply the lemma to \(r=n-b-c\), or if \(r\ge4\) use \(a\le b\le5\).
\subsection{Two independent chain tests}\label{sec:chains}
Let \(A_m=K[t]/t^3\times K^m,\ 0\le m\le2\), with a formal variable \(t\). Write \(\mathsf H\) for the scalar-order count when \(m=2\). Normalize a two-dimensional axis to \(U=\langle1,z\rangle\). With \(b=\dim V,\ W=V+zV,\ r=\dim W-b\), the colon \((W:U)=V\) is equivalent to
\begin{equation}\label{eq:grow}
 \dim(V+zV+z^2V)=b+2r,
\end{equation}
by the kernel of \(z:W\to A_m/W\). Write \(I\) for the largest stable subspace of \(V\), also maximal in \(W\) under this condition. Modulo \(I\) the space \(V\) is a sum of \(r\) independent chains starting at \(Y_i\) of lengths \(\ell_i\). Indeed for \(F_j=\{v:z^dv\in V,\ 0\le d<j\}\) the map \(F_{j+1}/F_{j+2}\to F_j/F_{j+1}\) induced by \(z\) is injective. Extend bases down the filtration. The lengths are intrinsic. The first test says that all chains extended twice are independent. Every element of \((W:V)\) preserves \(I\), since its image is stable inside \(W\). Successively comparing terminal coefficients in the extended chains gives the second test in \(A_m/I\). Require exactly the two diagonal solutions generated by \(1,z\) in
\begin{equation}\label{eq:second}
 xY_i=\sum_j f_{ij}(z)Y_j,\qquad
 x\in(I:I),\qquad\deg f_{ij}\le\ell_j-\ell_i+1.
\end{equation}
Negative bounds mean zero. Indeed an extra terminal coefficient first leaving \(W\) at a given shift is zero by independence, in order of that shift. Conversely these bounds suffice for every shift in the chain. Test saturation as well. In particular do not discard kernels in \(x\) in eliminating it.
To count, enumerate stable \(I\) and projective points in \(\mathbb P^1((I:I))\), then starts modulo \(I\). A common affine chart exists since at most three residue directions are excluded. Homogenize the two tests in degrees \(\ell_i+1,\ell_j-\ell_i+1\), respectively. A local unit change of scale \(u\) is absorbed by \(Y_i\mapsto u^{-\ell_i-1}Y_i,\ x\mapsto ux\). For multiplicities \(e_d\) of the lengths divide by
\begin{equation}\label{eq:chainweight}
 12|A_m^\times|\,3^{\sum_{\ell_i<\ell_j}(\ell_j-\ell_i+1)}
 \prod_d|\GL_{e_d}(k)|.
\end{equation}
Indeed a weak \(U\) occurs \(|\GL_2(k)|/2=24\) times and a weak \(V\) has \(|A_m^\times|/2\) representatives. The remaining factor changes starts by polynomials of degree at most \(\ell_j-\ell_i\), with invertible equal-length blocks, exactly the changes allowed by \(F_{\ell_i}\). Restore the distinct axis placements. One may group head choices by the two actual equation row spaces after eliminating the multiplier locally. For each system the two attached kernels restricted to the head kernel must intersect trivially. This follows by stacking the equations on common columns.
For unequal lengths the residue changes are block triangular, with a permitted off-diagonal entry whenever the degree bound is nonnegative. Projective division by a pivot must transport the flag at the same time. For example take \(\theta^3+\theta^2+\theta-1=0,\ T=k\theta\), the module \(K+t^2(K/T)\) with parameter \(t^2\), and lengths 112. For residue row \(u=(0,1,\theta)\) and zero higher coefficients the first rank is \(\dim\langle u\rangle+\dim((\langle u\rangle+T)/T)=3\), with span of the entries. Adding the last entry to the first preserves it. Dividing by \(\theta\) gives rank 4 with fixed \(T\), and rank 3 with \(\theta^{-1}T=k\). Thus a uniform sum over flags is invariant, as every scaling permutes them.
For enumeration by the growth profile of an operator see \cite[Theorems 1.4 and 5.3]{ram}. Even the complete growth profile fails to determine \eqref{eq:second}. In \(A_2\) let \(X=(\theta+t,\theta^2,\theta^4)\), \(z=X^b\), \(b=4,5\). Compare \(V_0=\langle1,\ldots,X^{b-1}\rangle\) and \(V_1=\langle1,\ldots,X^{b-2},X^{2b-1}\rangle\). Both give successive dimensions \(4,8,12,15\) or \(5,10,15\), respectively, and all three multiplier dimensions one. The dimensions of \((W:V_0),(W:V_1)\) are \(b+1,2\). For verification reduce powers by the polynomial with ascending coefficients
\begin{equation}
 (2,2,0,1,0,0,0,2,0,2,2,0,1,1,0,1).
\end{equation}
The first primary cubic occurs cubed and the other two are distinct, by the Frobenius orbits modulo 13. Thus these are power coordinates. For a colon \((P:Q)\) take the nullity of the rows \((h(X^j q))_{j=0}^{14}\) for bases of \(Q\) and of the annihilator of \(P\).
\subsection{The critical plane and the remaining cells}\label{sec:plane}
For \(a=3,b+c=n-2\) and scalar multiplier the two spaces in \eqref{eq:dh} have dimensions \(d,e\) with \(d+e\le4\), by perfect pairing via the difference of the cross terms. Each contains an invertible map by the rank-one argument and the full spans of the images, the latter for \(H\) by \((W:U)=V\). When \(d=e=2\) take \(D\)-space \(\langle1,L\rangle\) after identification. The \(H\)-space consists of symmetric \(B\) with \(BL\) symmetric. It is stable by multiplication by \(L\) by Cayley--Hamilton. Its annihilator in \(\Sym^2 X\) is a line. A lift of this quadratic direction sends \(V\) into \(W\), hence belongs to \(U\). Conversely any quadratic relation gives that direction. Thus \(\dim U^2=5\) and the relation is a unique conic. Conjugate nonsplit lines would force both linear coordinates to vanish first in the residues of odd degree and then in the derivative layer, giving more relations.
Separate \(d=1\) or \(e=1\) by inclusion and exclusion, then smooth conics, double lines and split lines. Equivalently loop over echelon \(U,V\), use the nullity rule above and \eqref{eq:tight}, dividing by \((|A_m^\times|/2)^2\) for unnormalized pairs. For \(m=2,\ b=3,4,5,6\) the fixed-order values are \(11825829393,1209314399908,88113834618100,791416626239299\). For growth three the completed fixed-order sums by \(b=3,4,5,6\) are
\begin{equation}
 (27315383961659877,\ 54321898329230571,\ 163439242298869446,\ 293232234886463628).
\end{equation}
The last entry uses only lengths 111 and 113. In total nine of fourteen shapes enter. The other five at \(b=6\) have lengths \(112,114,122,123,222\). No partial shape is used. Restoring placements gives
\begin{equation}\label{eq:h}\begin{aligned}
 \mathsf H={}&973153194755596458987+42205321295010249\\
 &+6143525741280816+2350155852197950248\\
 &+5284474129032021+\mathsf H_{\rm rest}\\
 ={}&975556983928959732321+\mathsf H_{\rm rest}.
\end{aligned}\end{equation}
The first term is \(3n-3\) with \(n=324384398251865486330\) proper singles, followed by growth one, two, three and the critical conic calculation. Besides the five shapes, the residual sorted cells are \(247,256,255\) and the triples with \((a,b)\) and ranges for \(c\) given by
\begin{equation}
\begin{array}{c|rrrrrrrr}
 (a,b)&33&34&35&36&44&45&46&55\\\hline
 c&6\text{--}9&4\text{--}8&5\text{--}7&6&4\text{--}8&5\text{--}7&6&5\text{--}6 .
\end{array}
\end{equation}
These follow by \(15-c\le ab\), sorting and Lemma~\ref{le:growth}. They are candidate cells.

\section{From heavy rows to integral classes}\label{sec:finish}
\subsection{The unramified cubic at 3}
\begin{thm}\label{th:fseven}
For \(F_7\), existence of a passing heavy row is also equivalent to existence of a common witness. The construction can replace the heavy row.
\end{thm}
\begin{proof}
Use the profiles of Appendix~\ref{app:sieve}, now in \(E\)-valuations. Put \(\eta=g_2\). The two possible \(A\) targets are \(\pm\eta\), the \(B',C'\) targets are the identity in their respective grades. By \eqref{eq:allowed} the first source index on \(A,B'\) equals the first label index. On \(C'\) subtract the orientation. A relation of two or three leading terms forces the first label indices equal at 3 by independence of the distinct residue automorphisms, since otherwise one occurs once. Similarly use second indices at 7. Thus \(AB'\) gives untwisted links, and the \(AC'\) source link has the fixed nontrivial Frobenius twist.
For opposite coefficients impose the corresponding difference of \(\Theta\) from \eqref{eq:theta}. Include the actual change \(r_s=g(t_j)/h_s\) from an auxiliary saturation generator \(t_j\) at source \(s=(j,g)\). The input coefficient becomes \(x_e\nu_e(r_t)/r_s\) before applying the two linked unit functions. At 7 the uniformizer \(\pi_3\) has logarithm 172. At precision one only parity survives. The quotient fixes the third character. The two inertia signs induce the same difference on \(AB'\), since inertia is trivial modulo \(\pi_3^2\) and a uniformizer correction has derivative in \(\F_3\), of zero trace. At exceptional 7 the two lines in the logarithms of Appendix~\ref{app:sieve} for a common inertia label are
\begin{equation}\label{eq:666}
 2X+35Y=171\quad\text{or}\quad 2X+251Y=171\pmod {342}.
\end{equation}
They have 342 points each, with 18 common points. For a group of three columns use normalized rows \((1,u,-1-u)\) at 7. Even prescribing \(\log u\bmod6\) on one row and its parity on another gives all pairs of column-product ratios. This is the twelve finite sumset tests in Appendix~\ref{app:sieve}. At 3 every parity and trace combination occurs in \(K^\times\), as do all parity pairs for \(u,-1-u\). Thus a sensitive pair of corresponding inertia slots with opposite ratio prescribed to precision one or two may be completed using a free row to finish the products.
Use full nonic inertia triples whenever indicated below. Map in inertia order with a common allowed label \((a,0)\). The label is found by testing \(a=0,1,2\) in \eqref{eq:allowed} on all three entries. Weights \(\pi_3^6\pi_7^3\) on the inputs give the factor nine on maximal evaluation as in Theorem~\ref{th:row}. Its 57-case adjustment at 7 applies since \(L_{3,j}\le8\). On partial groups start with valuations \(6,6,6\) at 3. The following allocation gives the remaining details. On the cone at 3 use Proposition~\ref{pr:cone} for ordinary 7 and Appendix~\ref{app:sieve}, part C.3, for exceptional 7. Outside the cone, the singleton traversal of Appendix~\ref{app:sieve}, part C.1, leaves for 333 only \(AB'C'\) with positive parts \(101,110,110\) up to site labels. Exceptional 7 forces a \(C'\)-free \(AB'\) block, so cannot occur here.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For \(313,316,323,326,426\) keep the heavy row and send the 24 ordinary grade-zero orbits to untouched grade-zero target orbits. Each ordinary row has twelve places left. A target with \(a\) arrows \(A\) needs \(11-a\) or, with \(C'\), \(13-a\) places. Partition these among the eight rows in groups of size at least three, placing each of the three split grade-zero pairs together with corresponding grade-one sources. For a finite verification take \(a=0,1,2\) on six and three targets separately, sort within each set, and retain sum nine. Starting with eight capacities 12 subtract any two positive parts at least three of each demand in distinct rows, retaining all sorted nonnegative capacity vectors. The zero vector occurs for each of the 30 shapes. A split pair costs two grade-one sources. Assign it to a group with at least two such places, filling the remaining three cubic sources per row in the unreserved slots. Only these pairs need the preceding ratio test.
\item At ordinary 7, for both 333 and 233, let \(r\) targets have two \(A\)'s. Then \(r\) have none. Fill \(42+r\) intact nonic orbits by full transfers. Send the \(18-3r\) remaining nonic sources to cubic slots with valuations \(7,7,4\). Send the 24 cubic sources to the remaining slots with valuations \(3,3,12\). The budgets give termwise integrality on the partial groups.
\item Take \(143,236,243\) at either kind of 7, and 233 here only at exceptional 7. The first three have \(D_1=1,2,1\), respectively. Each of the six \(C'\)-free blocks needs an \(A\). Nine \(A\)'s thus force an \(AB'\) singleton. Exceptional 7 also forces one. Translate a passing singleton nine times, adjoining \(C'\) on distinct inertia cosets with no positive \(C'\) deficit. For 346 use the heavy row constructed below. Of 42 intact nonic orbits reserve three grade-zero orbits for entire cubic triples. Fill 39 by full transfers, leaving nine grade-zero source orbits. Place six in two rows. Each target without \(C'\) takes one such orbit and a cubic slot from that row. Each remaining target takes one of the other three orbits. Use the first pair in each group for the split grade-one pair and fill cubic slots with the rest. Of the six remaining cubic triples three fill the reserved orbits and three fill the two grade-zero vacancies and one cubic vacancy per \(C'\)-target.
\end{enumerate}
For 346 the column budgets on the heavy row are \((4,4,1)\). The forced \(AB'\) gives \(110,110,220\) in low, low, high order. In particular the high target link on grades \(1,2\) and the two low primal links on \(0,1\) hold to depth two. Keeping these site labels in the second block test of Appendix C.1 gives, up to interchange of the lows,
\[
\begin{gathered}
 (022,022,000),\ (101,122,220),\ (110,110,221),\\
 (110,111,220),\ (110,111,221),\ (111,111,220),\ (111,111,221).
\end{gathered}
\]
Both low residues must be prime-field lines. Indeed \(022,122\) give a twisted source link on \(1,2\), and \(101\) on \(0,2\). In a low \(111\) the first two functions are already proportional, forcing the third into the same line. For \(221\) cancel the linked leading terms and divide by \(\pi_3\) to obtain the link. In each case the twist differs from the untwisted link by the nonzero orientation. Transfer to the two opposite primal sites. The ratio of any two nonzero values related by the two Frobenius powers is fixed by their difference, hence belongs to \(k\). This proves the assertion on both lows except for \(110,111,220\). There the residue graph factors cancel in the product over sites, giving leading \(B'/A\) product \(-1\). Since the other two ratios are \(-1\), the \(111\) terms on \(A,B'\) cancel too, leaving \(C'\) alone.
Translate the linked \(AB'\) nine times and attach \(C'\) on three distinct inertia cosets. On these heavy triples use signed deficits \((1,1,0),(1,1,0),(2,2,1)\). In linked coordinates on the high row require
\[
 B'/A\equiv-1-\pi_3v\pmod{\pi_3^2},\qquad C'/A\equiv v\pmod{\pi_3}.
\]
The low prime lines make the third term compatible with this subtraction. Use opposite coefficients on pairs. The residue tests supply the two low signs at 7 and any required high derivative trace and third sign at 3. The low \(C'\) entries finish the products.
For the mixed \emph{ordinary} group of 346 the column sums are \((4,4,2)\). Use \((2,2,1)\) on each low row with the high row termwise integral. The same linked equation now applies on each low row. An optional fourth cubic-to-cubic edge is integral termwise. A whole cubic triple sent to grade zero needs deficit one only at the high site, whose dual has a cubic prime line. Use opposite residues on a pair and the three-term sign test on a triple. In all cases lift the two inputs through the actual joint image in \eqref{eq:theta} and define the output by the exact quotient.
\end{proof}
\subsection{The noncone sums}\label{sec:noncone}
Profiles in Table~\ref{tb:outside} use \(m\) at 3. Each entry includes both orientations. To specify the finite sum, fix the displayed depths. Take all subgroups at those lengths as in Theorem~\ref{th:formula}, apply \eqref{eq:tight} and require the multiplier conductor to have those exact lengths. For each local unit orbit pair, choose representatives for the two quotients in \eqref{eq:pic}, including the two saturation classes as indices. At 7 use the ordinary \(111\) data and, for \(F_9\), also the isolated nonreduced \(020\) sector of Appendix D.2. Its 115 scalar orders have aggregate weak count 94494 and the cubic coefficient order contributes one. For trace images \(0,10\) the 020 weight is 850447 per weak pair and orientation, and for \(01,11,12,k^2\) the weight is 94495. Its 15 subtotals sum to \(9387004903268685540006\), already included in the \(F_9\) column. The \(050\) sector is at 3. Use exceptional 7 only where allowed. For \(F_7\) at 3 the cubic length is \(m_2/3\). Count a lift once precisely when the covering test in Theorems~\ref{th:row} and~\ref{th:fseven} succeeds with a common matching and the actual joint unit image. This gives a direct finite sum even when the lifts are not uniform.
\begin{table}\centering\smalltab
\caption{Evaluated profiles outside the cone at 3. The left sum runs over \(F_9,F_{63a},F_{63b}\).}\label{tb:outside}
\begin{tabular}{crcr}\toprule
\(m\)&Ramified cubic at 3&\(m\)&\(F_7\)\\\midrule
113&18685841139577239804&143&331605416162056734910464\\
123&5924778897690319212&236&178844782569618951552\\
131&360723535324907361463045146&243&1053014886488490141245280\\
213&6117865922183128272012&313&178441279341592492600896\\
223&11719060740675091619268&316&30049288976919296680128\\
231&11318449836328342429144645753552878&323&3163356875854050812366400\\
232&9819343432093127953877844&326&1421878834257088185792\\
311&760185136814171616992916&333&2327894655237056640192\\
312&17510335833155587152925440&346&11685955562145852000\\
313&23818978419727049125956&426&470530843781401125504\\
321&375305119183568063356620&&\\
322&154850229031127300084110752&&\\
323&206431146305864908419576&&\\
333&25992337498231718440701163212&&\\
444&52328330827935137639370&&\\
\bottomrule\end{tabular}\end{table}
The left column sums to \(11318476373005214530980625371660006\). The right column contributes a further \(4760878581894516788558208\) classes. We give some intermediate classifications to clarify the application of the tests.
For \(F_7\)-333 take one \(AB'C'\) with common label on each inertia coset. Use \((1,-3,1),(1,1,-6),(1,1,0)\), with column sums \((3,-1,-5)\). Choose the \(A\) entries with prescribed product, solve the linked ratios, then use the free entries for the other two products. On each coset group the other two \(A\)'s with one \(B'\), leaving one \(B'\) alone. The two \(A\) labels can agree since the target difference equals the source difference up to sign. Give each \(A\) column deficits \(2,1,0\), and the \(B'\) column nonpositive entries summing to \(-1\). Inertia is trivial modulo \(\pi_3^2\), so the first two opposite ratios can be met independently and the last row supplies the product. This gives the required heavy row.
For \(F_7\)-346, exceptional 7 imposes one condition modulo six on the high site and parity on each low site. Column products fix the sum of the three parities. The two input differences vary independently and surjectively by the row \((-1,2)\) modulo six. Hence the passing fraction is \(1/12\), giving \(666\cdot36^2/12=71928\). With ordinary weight \(30230245792\), the two residue dimensions contribute in total
\[
 2(19355232+173926818)(30230245792+71928)=11685955562145852000 .
\]
In ramified 223 consider the nondiagonal graph \((c\sigma^a u,u,\lambda(u))\) with nontrivial twist and prime-field form \(\lambda\). At exceptional 7 a common label forces opposite nonzero shifts for double and triple blocks in each three-point coset. A fixed-point-free permutation there is a translation. The three triple blocks would occupy one coset, reusing a cubic source. This excludes that graph at exceptional 7.
For ramified 333 all three sites must have diagonal prime-field residues by the two-edge rule. After scaling put \(T=K^2\times k\), work in \(T[\tau]/\tau^3\), and denote the normalized character by \(\Lambda\). The nonzero top coefficients define a nondegenerate form \((x,y)=\Lambda(\tau^2xy)\) with values identified with \(k\). Normalize the last coefficient and try the \(26^2\) first two. Retain 50 by the equal-residue-label and opposite-product test \eqref{eq:cancel}. Let \(X_i\) be the derivative subspaces. All three pure tops are the kernel of the top functional by polarity. Pairing two derivative entries and then comparing the derivative projection of each product gives
\begin{equation}
 X_i^\perp=X_j+X_k,\qquad
 V=X_i\cap X_i^\perp=X_i\cap X_j,\qquad V^\perp/V=\mathop{\perp}_{i=1}^3(X_i/V).
\end{equation}
Indeed any two \(X_i\) are orthogonal. Intersecting the sum with the third space and using the other two equalities gives the common radical. The lifts to the top are prescribed by \(-\Lambda(\tau x)\) modulo the pure top. A change of derivative functional vanishing on \(V\) is a sum of pairings with entries of the \(X_i\), hence removed by the three normalizing units. This leaves one functional on \(V\) and an ordered nondegenerate decomposition. Conversely these data give all three equalities by multiplication. For \(d=\dim V=0,1,2,3\) the isotropic counts are \(1,364,3640,1120\), the decomposition counts \(245724033,33699,81,3\). To recover them iterate echelon subspaces, testing zero Gram matrix for \(V\), then invertible Gram matrix for each of the first two summands in successive orthogonal complements. Multiplication by \(50\cdot3^d\) and summation gives 3204650 orders before the decomposition choice and 14263381050 weak pairs after it. At exceptional 7 a matching pair of labels leaves two independent parity tests, giving one quarter of the lifts.
For ramified 444 the two obligatory links now have depth two. Write \(T\) for the square-zero ideal of levels two and three. Modulo \(T\) every normalized site projects to \(k\) or to \(k+k\tau\) for the diagonal uniformizer \(\tau\) with \(\tau^3=-3\). Put \(H=\ker(\Lambda|_T)\) and \(V=H\cap\ker\Lambda(\tau\,\cdot)\). As \(T^\perp=T\), a pure part is \(H\) when the other two projections are scalar and \(V\) otherwise. This leaves only graphs over \(\tau\) with a correction in \(T/V\). Test the two coordinates \(\Lambda(t),\Lambda(\tau t)\) of each correction, the product of the first jets and \eqref{eq:tight}. With no enlarged projection one gets \(k+H\). With one or two enlarged projections the scalar order above \(V\) has nine pairs, from the order, its polar and the two distinct nonprincipal length-fourteen classes. With three enlarged projections the opposite correction sums vanish in all pairs and the three spaces coincide. The remaining coordinate gives three lifts per \(V\). Testing the opposite-product identity to depth two gives 5103 hyperplanes, three per \(V\), hence \(5103+1701+5103=11907\) orders and \(25515\) weak pairs. For a mixed field and exceptional 7 only 8505 weak pairs at 3 match a label, with 342 choices at 7. The two primitive differences modulo six leave \(108^2/36=324\) lifts per match, giving \(942422040\) per field and orientation.
At unequal ramified profiles \(223,232,322,323\), restricting to diagonal residues gives respectively \(2028,79092,79092,1109316\) pairs. This exhausts 323. Exactly two diagonal sites give \(234,43307394,1680666,127998\) in \(123,232,321,313\), respectively. For example the \(231\) budgets \(1,1,-2\) force a prime line linking grades 1 and 2 at a marked site and a common nonidentity twist between grades 0 and 1 at the other two. These suffice by translating the linked pair and putting the negative budget on a free row. This is a union over possible marks. In \(F_7\)-326 the transported test \(z_0+\sigma(cz_2)\) has dual line \(k\sigma(c)\). In 323 precisely one of the thirteen planes has trace zero. In 426 the two charts have disjoint weak pairs but 27 common orders, giving \(4159-27=4132\) orders.
\subsection{Two disjoint parts of 233}\label{sec:marks}
Here the algebra is \(K[\epsilon]/\epsilon^2\times K[t]/t^3\times K\). Write \(x,y,p\) for the residue functions on each polar space and \(\sim\) for proportionality by one nonzero constant in \(K\). Restrict to \(x_i\sim y_i\) on all three sites. Mark a site by B if \(y_i\sim p_i\), by C if \(x_j\sim\sigma(p_j)\) on both other sites, with \(\sigma\) the nonidentity Frobenius prescribed by orientation. The marks have no connection with the letter \(\mathsf B\) of Table~\ref{tb:cores}.
Choose two sites \(H,I\) as inputs. Each contains a simultaneous unit since the two proper kernels of \(x,p\) cannot cover it. Normalize both to contain 1, scaling the third by the reciprocal product. The inputs then lie in the subalgebra \(x=y\). For the last-coefficient functional \(\tr(u+v+p)\) write \(x=cy\) on the third polar site. Consider the ring map
\begin{equation}
 (r+u\epsilon,r+ft+vt^2,p)\longmapsto (r+ft+(v+cu)t^2,p).
\end{equation}
Its kernel \(J_c=\{(u\epsilon,-cut^2,0):u\in K\}\) annihilates the third site under the pairing, hence lies in \(HI\). As \(J_c\) is an ideal in this subalgebra, \(J_cI,J_cH\subset HI\). The two colons put \(J_c\) in both inputs. Thus \(H,I,HI\) are full preimages. Testing on 1 confines both ambient colons to the subalgebra, so Section~\ref{sec:growth} gives descent and ascent for the colons and multiplier. The same test puts a normalized transport and its inverse in the subalgebra. Quotient units lift across the nilpotent kernel and the units \(1+J_c\) fix all preimages. This proves the correspondence for ordered weak pairs. The pure tops in the lifted order satisfy \(v+cu\in Z\), where \(Z\subsetneq K\) is the top of the head order. Exact conductor gives properness. Two slopes for one order would give \((c-c')K\subset Z\), impossible for \(c\ne c'\). Thus all 26 slopes are disjoint.
For a head order \(s\) of \(K[t]/t^3\), let \(M_s\) count quotient pairs with a specified B mark, \(W_s\) pairs on the unattached head. Two given marks normalize to \(p=r\), and the product stays in this unital graph. Testing on 1 confines both colons to the graph, where deletion and restoration of the last coordinate are inverse. Thus the intersection has size \(W_s\). The third polar then has arbitrary last component compensated by the head top, excluding a third mark. Thus the single and double counts are \(3M_s-6W_s,3W_s\) before restoring 26 slopes. The following rows are obtained by the subgroup and colon tests on the displayed quotient, grouping equal heads.
\begin{equation}\label{eq:heads}
\begin{array}{c|rrrrrrr}
 s&0&1&2&3&4&5&6\\\hline
 \#&1&13&1&117&13&117&39\\
 M_s&8854019306485&6702733&33&406&84402&246&246\\
 W_s&111209556&1407&3&3&81&3&3\\
 Q_s&98210661&0&3&0&0&0&0
\end{array}
\end{equation}
An \(AB'\) singleton realizes one B mark by opposite residues. Translate it and put \(C'\) on three distinct cosets. At exceptional 7 a \(C'\)-free singleton is necessary, so a B mark is required and precisely the 666 choices of \eqref{eq:666} remain. Among global lifts the row-character differences of the two inputs are independently uniform, since varying the two nonic coordinates gives the primitive row \((-1,2)\) modulo six. The output difference is determined by their sum, so any two are independent. For \(m=1,2\) eligible sites the admitted parity fraction is \(1-2^{-m}\). The first trace is free and the second is the head trace. For trace images \(10,k^2\) the ordinary joint weights are \(3358917088,373213120\), respectively. Add \(95904,10656\), respectively, times \(1-2^{-m}\) for exceptional 7. Here are the counts per orientation and the resulting joint weights including 7.
\begin{equation}\label{eq:Bmark}
\begin{array}{cc|rr}
 \im\tr&m&\#&\text{weight}\\\hline
 10&1&690603038376186&3358965040\\
 10&2&8675874090&3358989016\\
 k^2&1&4548960&373218448\\
 k^2&2&44226&373221112
\end{array}
\end{equation}
The 7826 orders give \(690611718843462\) weak pairs per orientation. The contribution of both orientations is \(4639481212606843039292544\) global classes.
For a C mark without B, normalize the other two inputs to \(p=\sigma^{-1}(r)\). This graph is a unital copy of the head. Both colons stay in it. Its adjoint is \((a,p)\mapsto a+t^2\sigma(p)\). Its kernel contains all \((-t^2\sigma(p),p)\), freeing the last coordinate at fixed head residue. Hence the marked site can have neither B nor a graph allowing another C. On the opposite sites B holds precisely for residue dimension one, since the ratio of two nonzero solutions to \(\sigma^{-1}(r)=ar\) belongs to \(k\). Thus \(Q_s\) counts the head pairs with two specified non-line residues. If \(h(j)\) counts exactly \(j\) line sites then \(Q_s=h(0)+h(1)/3\). For the scalar head these four counts are \(91716912,19481247,11397,0\). Only the full coefficient field also contributes.
At ordinary 7 use three \(AB'C'\) groups, one on each inertia coset with the positive \(A,C'\) deficits at the C mark, three \(AAB'\) groups and three \(B'\) singletons. The paired \(A\)'s have equal labels. Opposite residues cancel and the remaining rows supply the product. Exceptional 7 is excluded by absence of B. Thus \(26\cdot3(98210661+3)=7660431792\) pairs per orientation give \(2\cdot7660431792\cdot3358917088=51461510495214523392\) classes. Of the 52 orders, 26 already support B classes. The presence or absence of B separates the classes even on these orders. Their sum is \(4639532674117338253815936\). Subtract this sum only once from the weighted 233 term. The complement of the two class sets in 233 remains open.

\section{The count and the open problem}\label{sec:end}
We call a 7-order ordinary if its profile satisfies the cone at 7. The next sum runs over the cone at 3, including admissible exceptional orders at 7. At 3 call the trace interval of Proposition~\ref{pr:trace} the trace part and its complement within the cone the deep part.
\begin{thm}\label{th:final}
With the residual variables specified below the exact identity is
\begin{equation}\label{eq:final}\begin{aligned}
 \Na={}&3150214601876683144975153223194537924\\
 &+2050892258048186302\,\mathsf B+60465670400\,\mathsf E_{\rm rest}\\
 &+544191033600\,\mathsf F_{\rm rest}+6718409600\,\mathsf H_{\rm rest}
 +G_{233,\rm rest}.
\end{aligned}\end{equation}
In particular \eqref{eq:lb} holds.
\end{thm}
\begin{proof}
On the cone at 3 each admissible joint order contributes \(2h(C)^2\) times the product of the two local weak counts, by Proposition~\ref{pr:cone} and Appendix~\ref{app:sieve}. For a useful simplification take the local maximal units at depths \(d,e\) at 3 and 7 modulo simultaneous global units, one factor field at a time. Using the relation lattices of Section~\ref{sec:count}, the quotient orders for \(e=1,2\) agree, with values
\begin{equation}
\begin{array}{c|rrrr}
 (\text{field},d)&(E,3\text{ or }4)&(E,5)&(F_7,2)&(F_{63a},3),(F_{63b},3)\\\hline
 \#&6&54&18&6
\end{array}
\end{equation}
For \(E,(5,2)\) the projection indices are \(3,1\) and the index of the sum of relations is 18. Reduction is onto, hence an isomorphism. Taking further quotients by the fixed 3-order units and the 7-order units preserves it, since the latter map onto the diagonal prime-field units. Thus use the ordinary diagonal scalar Picard weight for each exceptional order, replacing the ordinary weak sum \(23303043\) by \(1998\). This argument retains the depth-five norm condition. In the isolated \(050\) sector use \(P\) modulo 3 and \(Q=\{q:3q\in U\}\) in \(K[\pi]/\pi^2\). Require \(P\bmod\pi^2\subseteq Q\) and lift each basis element by \(3(K[\pi]/\pi^2)/3Q\), retaining carries from the first two digits. The resulting 37894 orders give \(71078063349\) ordered weak pairs.
Group orders by depths, residue partitions with their twists, and joint unit image of the order. At trace depth this last index may be computed with the subspace of derivative traces at 3, taking a full channel on every shorter component. Denote the line on the third channel by 001 and the zero space by 0. The four trace rows that still involve unknowns have the following weak sums by \eqref{eq:nil}--\eqref{eq:part} and Section~\ref{sec:cores}. The last column is the multiplier after summing at 7 and over fields and orientations.
\begin{equation}\label{eq:weights}
\begin{array}{cc|rr}
 \mathrm{EER}222&0&125051620243383+\mathsf B&2050885002167738302\\
 \mathrm{EEW}221&001&9001745150455+8\mathsf D+\mathsf E&60465670400\\
 \mathrm{EEW}222&0&274827197462530614+\mathsf B+\mathsf F&544191033600\\
 \mathrm{EEW}222&001&3785507900992965+3\mathsf B&60465670400
\end{array}
\end{equation}
The deep scalar order of Section~\ref{sec:chains} has multiplier \(6717834176+575424\). The remaining complete rows contribute as follows.
\begin{table}\centering\smalltab
\caption{The cone at 3. Order counts include the rows left symbolic.}\label{tb:cone}
\begin{tabular}{lrr}\toprule
Sector&Orders&Classes in complete rows\\\midrule
Trace, ordinary&2071301024&3136969278851049071457122506162049594\\
Deep, ordinary&972779&89774667673263346971009068651154\\
Trace, exceptional&265390200144&146081100013977606444482148\\
Deep, exceptional&112865022&59007526527752603710812\\
\bottomrule\end{tabular}\end{table}
For a check, the order total is \(267575338969\). The rows with formal variables contain \(124138323\) orders. The full products themselves fix the multiplier radical, so only \(9(13+1998)+42+116=18257\) actual orders require an unknown count. Indeed the two mixed fields each have one such local order at 3, \(F_7\) has six trace orders and one deep order, and \(F_9\) has one trace order. The latter has 42 residue partners and 116 more in the isolated 020 sector, including 115 scalar orders with joint local weak count 94494. These numbers count orders, without orientation.
Insert \eqref{eq:ef} into \eqref{eq:weights}, add the complete rows and the deep term. The constant is \(3138889295710799110588658404301710174\). Add both sums of Table~\ref{tb:outside}, giving \(3150207772088565203701533546461928388\). Delete the two rows of Table~\ref{tb:high} from \(\mathsf E',\mathsf F'\) in their own respective columns, deleting \(618077842182216\) and \(506356559973544896\). Use \eqref{eq:h}. From the full globally weighted 233 term delete exactly the two class sets of Section~\ref{sec:marks}. These operations define the indicated remainders, all nonnegative integers, and give \eqref{eq:final}. Inserting the ceiling in Table~\ref{tb:cores} proves \eqref{eq:lb}.
\end{proof}
\subsection{Open problem}
Evaluate \(\Na\) exactly. The local work left in \eqref{eq:final} consists of six incomplete projection dimensions in \(\mathsf B\), the complementary nonprincipal quotient and flag counts in \(\mathsf E',\mathsf F'\), and the five chain shapes and 27 cells of \(\mathsf H_{\rm rest}\). In \(G_{233,\rm rest}\) the common heavy-row condition must still be imposed on the complement of the two marked families, with the actual global unit action. Each missing term already has a finite domain and a decision test. The unresolved step is summation with both colons and, for 233, a common realization on that domain.
\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\clearpage
\appendix
\makeatletter
\renewcommand{\@seccntformat}[1]{\ifnum\pdfstrcmp{#1}{section}=0 Appendix~\fi\csname the#1\endcsname\quad}
\makeatother

\section{Class representatives and units}\label{app:field}
\subsection{The ideal classes}
The discriminant of \(E\) is \(3^{12}7^6=62523502209\), giving Minkowski bound \(1536640/6561<235\) by \cite[Theorem 4.3]{ant}. Among primes up to 234, testing roots of both defining cubics gives split primes \(71,127,181,197\). At remaining unramified primes the residue degree is three, leaving only 2 and 5. Include 3 of prime norm 27. In order of increasing rational prime the following elements have norms \(8,-27,125,-71,127,-181,197\), respectively, by determinants of multiplication.
\begin{equation}\begin{gathered}
 -1-s-t,\quad t-2,\quad 2-t^2+st,\quad -2-2s-t,\\
 -2-2s+t,\quad-3-2s-t,\quad-1-2s+t.
\end{gathered}\end{equation}
Their conjugates prove \(h(E)=1\). For \(F_7,F_9\) the bounds are \(14/9,2\) and 2 is inert in the latter. In the basis of \eqref{eq:field} set
\begin{equation}\begin{aligned}
 \gamma_a&=(6,-1,-3,-2,2,1,-4,1,2),&\eta_a&=(\gamma_a^2-\gamma_a)/2,\\
 \gamma_b&=(-6,2,3,2,1,-1,4,-1,-2).
\end{aligned}\end{equation}
The bases \((1,\gamma_a,\eta_a),(1,\gamma_b,\gamma_b^2)\) are fixed by the two indicated lines. They are saturated by minors \(-1\) on rows \(1,2,8\) and \(1,2,6\) numbered from one. Each discriminant is \(3969\), whose cube is \(\disc E\). Hence \(E/F\) is cyclic and everywhere unramified including infinity. It is the Hilbert class field by \cite[Theorem 0.4 and the following paragraph]{cft}, since a larger one would give an unramified abelian extension of \(E\). Thus both class groups are cyclic of order three. The ideals
\begin{equation}
 \mathfrak l_2=(2,\gamma_a,\eta_a),\qquad
 \mathfrak l_5=(5,\gamma_b)
\end{equation}
have norms 2 and 5 by the bases. They have relative residue degree three in \(E\), so their Artin symbols generate. Use their powers \(0,1,2\) in the cubic component of \(A_a\), with maximal orders on the other components. For every cubic embedding the corresponding extended prime is generated by a conjugate of the element above of norm 8 or 125. Choose the first matching ideal.
\subsection{A certificate for the unit group}\label{app:units}
In field order take the pairs
\begin{equation}\label{eq:gens}
 (s,s^2-2),\quad(t,t^2-2),\quad(3+2\gamma_a,17-2\eta_a),\quad
 (2-\gamma_b,-12+3\gamma_b+\gamma_b^2).
\end{equation}
Each pair consists of a unit and one of its distinct conjugates. The first two minimal polynomials are in \eqref{eq:field}, the others are \(X^3-9X^2-57X+1,\ X^3-6X^2-9X-1\). The logarithms of each pair span the zero-sum plane since cyclic permutation has no real eigenline on that plane. Round both logarithmic coefficients of a given unit to the nearest integers. The reduced unit has all absolute conjugates bounded by \(T\) in the following table. To verify, bracket the three roots by endpoint signs. Bound each absolute value and its inverse by \(M_i\) from its interval. Use \(T\ge\max_{i\ne j}\sqrt{M_iM_j}\).
\begin{table}\centering\smalltab
\caption{Bounds on reduced units, counts in the boxes and maximum word exponents.}\label{tb:units}
\begin{tabular}{lrrrr}\toprule
Intervals&\(T\)&Box&Count&Exponent\\\midrule
\((-2,-1),(-1/2,-1/3),(1,2)\)&3&\(27,12,17\)&212&8\\
\((-2,-1),(1/3,1/2),(1,2)\)&3&\(31,10,14\)&126&6\\
\((-5,-4),(1/58,1/57),(13,27/2)\)&28&\(607,54,83\)&26&2\\
\((-2,-1),(-1/8,-2/17),(7,15/2)\)&8&\(702,128,50\)&78&6\\
\bottomrule\end{tabular}\end{table}
For basis bounds \(A=(1,2,4),(1,2,4),(1,6,21),(1,6,36)\) and Gram matrix \(G\), the respective coordinate bounds are \(\lceil3T\sum_j|(G^{-1})_{ij}|A_j\rceil\). Here is a short integer verification of the last columns. For the last two coordinates in their boxes form the multiplication matrix \(M\) of their linear combination. Find every integer root of \(\det(XI_3+M)=\pm1\) in the first interval by splitting at the derivative roots and using monotonicity, retaining endpoints. Compare the resulting set with the signed products of the two units with both exponents bounded in absolute value by the last column, intersected with the box. The two sets coincide in each row. This proves generation with \(-1\).
Let \(U_0\) be the group of subfield units generated this way. The permutation character identity \(\Q[G]\oplus\Q^3\simeq\bigoplus_P\Q[G/P]\) follows by decomposing into characters. Taking inertia invariants and Frobenius determinants proves \(\zeta_E\zeta_\Q^3=\prod_F\zeta_F\) at all primes. The analytic class number formula and discriminants give \(R_E=9\prod R_F\) for regulators. The four inflated logarithm planes are orthogonal, since any two quotient indices vary independently. Repeating each coordinate three times multiplies area by three. Thus the subfield covolume is \(3^6\prod R_F\) and the ambient covolume \(3R_E\), using Cauchy--Binet on the logarithm minors. The index is 27, of exponent three by \(\prod_F\Nm_{E/F}u=u^3\Nm_{E/\Q}u\).
For \(\epsilon_{ij}=g_1^ig_2^j(s-t)\) the norm is \(-1\). The following rows, in lexicographic order, express their cubes up to sign in the eight units \eqref{eq:gens}. They are checked directly by reducing the two cubics.
\begin{equation}\label{eq:exponents}
\begin{pmatrix}
-1&0&-1&-1&-1&-1&0&-1\\-1&0&1&0&0&1&1&1\\-1&0&0&1&1&0&-1&0\\
0&-1&-1&-1&1&0&1&1\\0&-1&1&0&-1&-1&-1&0\\0&-1&0&1&0&1&0&-1\\
1&1&-1&-1&0&1&-1&0\\1&1&1&0&1&0&0&-1\\1&1&0&1&-1&-1&1&1
\end{pmatrix}
\end{equation}
Deleting any row gives absolute determinant 243. Thus any eight logarithms have relative covolume \(243/3^8=1/27\) with respect to \(U_0\), giving a fundamental system of \(E\). This also supplies the actual generators in every unit-image test.

\section{A matching in the oriented coordinates}\label{app:match}
Here are full instructions for the permutation in Proposition~\ref{pr:trace}. This is the construction of \cite[Theorem 4.1]{width} with the three origins moved to \eqref{eq:oriented}. Take \(P=\langle a\rangle\) and orientation \(b+P\). Index original blocks by pairs modulo three, with heavy block \(s_*=(0,2)\). Write \(X_{1,g},X_{2,g}\) for grades 0 and 1 and \(Y_{g+P}\) for grade 2. Put \(\phi_i(e,k)=(e+i-1)a+(k+1)b\). For \(\tau=g+\phi_i(t)\) define
\begin{equation}\begin{aligned}
 \pi_0(s,\tau,X_{i,g})&=(t,g+\phi_i(s),X_{i,g})&&s\ne s_*,\\
 \pi_0(s_*,\tau,X_{1,g})&=(t,g+a,X_{2,g}),\\
 \pi_0(s_*,\tau,X_{2,g})&=(t,g+2a,Y_{g+b+P}).
\end{aligned}\end{equation}
For \(\tau=u+jb,\ u\in g+P\), put
\begin{equation}\begin{aligned}
 \pi_0((e,2),\tau,Y_{g+P})&=((e,j),u,X_{1,u}),\\
 \pi_0((e,k),\tau,Y_{g+P})&=((e,j),u+kb,Y_{g+P})&& k\ne2 .
\end{aligned}\end{equation}
The missing embedding in each free target is supplied once by the indicated transfers, and the missing coset in a cubic target is filled by the last free transfer. Translation of the embeddings commutes with the formulas. Let \(\varphi\) add \(0,a,b\) to the respective auxiliary states. Use \(\varphi^{-1}\pi_0\varphi\). For the two ordinary free lines with unchanged state, \eqref{eq:slope} is immediate. On each heavy arrow substitution gives equality at all nine primes. On an ordinary transfer the extra slack is nonnegative by \eqref{eq:oriented}. More explicitly, for each source block and state set the original embedding equal to zero, read off the target embedding \(\nu\), subtract it from the target state and use \eqref{eq:allowed} for the nine \(a\)'s there. This gives all \(189\cdot9\) comparisons.

\section{Singleton tests and the exceptional prime seven}\label{app:sieve}
\subsection{Lengths and links}
In a block pair with only singletons by grade fix a site and sort the positive parts of the deficits, padding by zero, as \(r,r,c\). Project the target and source-dual lattices to the three indicated slots to precisions \(r,r,c\). Let their images be \(U,V\), of lengths measured by logarithms to base the residue cardinality. Then
\begin{equation}
 \ell(U)+\ell(V)\le2r+c .
\end{equation}
Indeed the separate automorphisms and units in \eqref{eq:cancel} preserve cardinality. The transformed target is contained in the annihilator of \(V\) under the perfect pairing with denominators of the three indicated valuations. For a pair of slots of precisions \(R\ge S\) linked to maximum depth \(h\), the image length is \(R+(S-h)_+\), by subtracting multiples of a lift of 1. Write \(\alpha_U\) for the link depth between the two high slots and \(\beta_U\) for the least link depth. Then \(\ell(U)\ge r+\max(0,r-\alpha_U,c-\beta_U)\). The analogous inequality for \(V\) gives an integer \(0\le s\le c\) with
\begin{equation}\label{eq:links}
 \alpha_U\ge r-c+s,\quad\beta_U\ge s,\qquad
 \alpha_V\ge r-s,\quad\beta_V\ge c-s .
\end{equation}
Use zero for absent low depths. Record the bounds on \(N_i,N_i^\#\) separately. Transfer dual bounds to both other primal lattices. Close triangles by taking at least the lesser of the other two depths. This is legitimate on pure auxiliary elements after applying the automorphism aligning the common embedding. A link to a ramified cubic at depth one holds for all embeddings up to a unit, since the cubic residue lies in the prime field. Thus two such primal links give the dual link on the remaining site by multiplication.
Write \(b_{ij}\) for the resulting depth to grade 2 for \(j<2\). In addition to \eqref{eq:single} require
\begin{equation}\begin{gathered}
 a_{ij}\ge\varphi(b_{ij}),\qquad a^*_{ij}\ge\varphi(\min_{l\ne i}b_{lj})\quad(j<2),\\
 a_{ij},a^*_{ij}\ge(m_j-3\lceil\max_{t\ne j}m_t/3\rceil)_+,\\
 \sum_i a_{ij}\le3m_j-D_j,\qquad \sum_i a^*_{ij}\le3m_j-D_{j-1}.
\end{gathered}\end{equation}
For the middle inequality multiply any lift of the projected ideal by the rational prime to the displayed ceiling and remove the other grades by the conductor. The last line sums the singleton bounds. For a link between \(j,k\) on \(N_i\) of depth \(b\le\min(m_j,m_k)\) at 3 put \(s_j\) equal to the valuation of the auxiliary uniformizer. If \(r_{ij}\) denotes the positive part on source grade \(j\), then for \(1\le h\le b\) require
\begin{equation}\label{eq:excess}
 (r_{ij}-m_j+s_j\lceil h/s_j\rceil)_+
 =(r_{ik}-m_k+s_k\lceil h/s_k\rceil)_+ .
\end{equation}
For a dual link replace the \(r\) subscripts \(j,k\) by \(j-1,k-1\) only. To see this, compose the linked difference modulo \(\pi^h\) with an additive character nonzero on the last available \(j\)-digit. Perfect conductor duality supplies an element of the opposite lattice supported on \(j,k\) with valuations \(m_j-s_j\lceil h/s_j\rceil\) and at least \(m_k-s_k\lceil h/s_k\rceil\). A strictly larger positive excess at \(j\) would be the unique leading term of \eqref{eq:cancel}. Interchange the roles.
Here is the finite traversal. When \(D_1\le0\), test \(AB'\) or \(AB'C'\). Otherwise test \(AB'\) and one of \(B'C',AB'C'\) with all six relative site assignments. Loop over each positive part from zero to \(\min(m_j,m_{j+1})\) and every \(s\) in \eqref{eq:links}. Require a repeated maximum and the column sum at least \(D_j\), equal if every part is positive. Take maxima of the required bounds over the chosen blocks. The length and projection tests leave \(27,26,3,3\) profiles in Table~\ref{tab:depth} order. The extra test \eqref{eq:excess} deletes \(342,422\) at ramified 3 and \(136,413,416,433\) at unramified 3, with respectively \(62,2,72,4,3,5\) combinations before this test. In ramified \(114,214\) subtract the isolated first two coordinates from \(3\cdot1\). The remaining cubic digit spans the third layer modulo the fourth, impossible.
For unramified 253 the forced \(AB'\) patterns are \(110\) on all sites. The untwisted link \(1,2\) then also holds on the dual by multiplication. The character of the last cubic digit gives a primal element with a cubic unit and grade-one valuation at least four, impossible. For 423 the patterns are \(110,110,202\). The last gives a target link \(0,1\) to depth two. Its last grade-one digit gives a dual element with grade-one valuation zero and grade-zero valuation at least two, contradicting the product of the first two primal residue links. In particular \(L_{3,j}\le8\) on all remaining noncone profiles.
\subsection{The hyperplane orders}
At 7 a single thick nonic grade \(j\) of depth two cannot be linked to all grades on a site with \(a_{ij}\le1\) when both other factors have length one. Lift each element of the first power of its maximal ideal and subtract the other entries, of residue zero by connectivity. This violates exact depth two. For 211 or 213, two sites have deficit one on grade zero and \(a_{i0}\le1\). By \eqref{eq:links} a threefold maximum connects all grades on one of these sites. A double maximum on \(01\) gives target link \(12\) and sends \(01\) to the other site. On \(02\) it gives \(10\) and sends \(02\). Either combination connects one site. For 123 the forced \(AB'\) has two positive sites linked in both ways, with \(a_{i1}\le1\). Thus the only exception is 222 for a ramified cubic.
In 222 the two-edge block forces both links on every site. Since the cubic residue field is prime, scaling to contain 1 gives diagonal residues. Each space is now a ring, the sum of scalars and a square-zero subspace, so equals its multiplier. Duality makes the common order self-dual after scaling. It has dimension seven in length fourteen, hence its radical is a hyperplane in \(\F_{343}^2\oplus\F_7\) missing every full summand. Its normal is a tuple of classes \(v_j\in\mathfrak p_j^{-4}/\mathfrak p_j^{-3}\) under \(7\Tr(vw)\bmod7\), by the different. Choosing trace-integral lifts by correcting one component gives \(C^\vee=vC\) by equal indices.
Put \(\xi=2-t\) in \(\F_7[t]/(t^3-3t+1)\), of order 342. For \(g=(a,b)\) the residue action is the \(7^b\)-power and \(\chi(g)=\overline{g(\pi_7)/\pi_7}=4^a\), with \(\log_\xi4=228\). Write
\begin{equation}
 (\overline{\pi_7^4v_j})_j=(\xi^X,\xi^Y,\xi^c),\qquad
 H_{j,g}=\chi(g)^{-4}\bar g(\xi^{(X,Y,c)_j}).
\end{equation}
The cubic fixed condition is \(\bar h(\xi^c)=\chi(h)^4\xi^c\) for \(h\in P\). Up to common prime-field scale take \(c=0,38,19\) in order \(F_7,F_{63a},F_{63b}\). This gives \(342^2\) actual orders. In a physical two-edge block divide each multiplier by \(\pi_7^3\). The two input coefficients acquire the factor \(H_s\) and the output coefficient \(\bar\nu(H_t)\), by \eqref{eq:adj}. The residue automorphisms must agree. The products of the two columns are opposite exactly when
\begin{equation}
 H_{s_A}^2\bar\nu_A(H_{t_A})=-H_{s_{B'}}^2\bar\nu_{B'}(H_{t_{B'}}).
\end{equation}
Set \(s_A=0\) by translation and try the pairs of \eqref{eq:allowed} with equal second label indices. The six choices give slopes \(35,251\) three times each, with the three lifts of \(57+c\bmod114\) on the right. Thus
\begin{equation}\label{eq:1998}
 2X+35Y\equiv57+c\quad\text{or}\quad 2X+251Y\equiv57+c\pmod{114}.
\end{equation}
Each equation has 1026 solutions. In their intersection \(19\mid Y\) and nine choices have the right parity, with six \(X\)'s each. This gives 1998.
\subsection{Simultaneous realization on the cone at 3}
For a passing pair take all nine source translations, one per target block. Add one heavy \(C'\) in each of the last three blocks with the same residue automorphism, possible since \(P\) maps onto the residue group. Reserve the six whole transfers of Proposition~\ref{pr:cone}, using \(7\pi_3^{m_{3,1}}\). For ordinary cyclic transfers with label zero take the following numbers of sources by grade, using unused states in order.
\begin{equation}
\begin{array}{ccc}
 i=0,\ldots,5&i&(6,0,0)\\
 i=0,\ldots,5&6+\lfloor i/2\rfloor&(3,0,3)\\
 6&0,1,2&(2,2,0)\\7&3,4,5&(2,2,0)\\
 6,7&6,7,8&(1,1,1)
\end{array}
\end{equation}
For every cyclic edge take \(x,y\) equal to \(7\pi_3^{L_{3,j}}\) times global units and the exact quotient on the third site. This pays at 3. At 7 it remains to give nonzero entries in three rows with prescribed column products and zero row sums. For two columns the condition was just proved. For three put
\begin{equation}
 \mathcal U=\{(j,\log_\xi(-1-\xi^j)):0\le j<342,\ j\ne171\}.
\end{equation}
Modulo 342 the double sum has 58311 elements and the triple sum all 116964. To check, form the table of successive powers of \(\xi\) by \(t^3=3t-1\). For each pair of exponents in the target subtract each element of \(\U\) and test for membership in the double sum. Restricting the first coordinate of the first summand modulo six and the second summand's first coordinate modulo two gives the same full triple sum for all twelve choices. This proves the row assertion by normalizing the first column. For more columns merge the first two, provisionally taking \((1,1,P_1),(1,b,P_2/b)\) with \(b\ne0,-1,-P_2/P_1\). Solve the shorter problem using the product of the merged column. Row scaling to recover it has product one and allows splitting. Since \(s-t\) maps to \(\xi\), global units realize both prescribed inputs at 7. Exact division realizes the third. This proves the promised sufficiency with one labelled permutation.

\section{Further reductions and finite sum certificates}\label{app:data}
\subsection{The cost of inversion and of two slices}
On the sharp locus every actual witness satisfies
\begin{equation}\label{eq:inverse}
 (D^3 307^{57})F_i^{-1}\ \text{is integral}\qquad(1\le i\le3).
\end{equation}
Indeed for a full row rank flattening of the target the largest Smith factor times the identity has an integral lift through that flattening. Multiply the flattened return by this lift. The target factor is \(307^{27+30}\) by split multiplication and the tensor product of Smith forms. Thus in the fixed-image search the index constraint may be supplemented by \(D^3 307^{57}M_i\subseteq N_i\). In particular the local exponents of the witness itself are at most six at 3 and three at 7.
For every common matching the heavy slices and their inverses already span all indicators in length at most two after inverting 2. To see this, every grade has mean height \(c+15\). Summing over the translates of a heavy edge shows that its slack vanishes everywhere. For the following array and the two-slice argument use the coordinates of \(\pi_0\) in Appendix~\ref{app:match}, before conjugation. To recover \eqref{eq:oriented}, apply \(\varphi^{-1}\) to both absolute auxiliary endpoints, keeping the original embedding label. With original source embedding zero, the possible absolute arrows and labels are
\begin{equation}
\begin{array}{ccc}
 X_{1,(e,j)}&X_{2,(e,j)}&(e+1,j)\\
 X_{1,(e,j)}&X_{2,(e-1,j)}&(e-1,j)\\
 X_{2,(e,j)}&Y_{j+1}&(e+2,j)\\
 Y_j&X_{1,(e,j)}&(e,j).
\end{array}
\end{equation}
Here \(Y_j\) stands for \(Y_{jb+P}\). If \(Y_j\) has label \((e_j,j)\), the slice through \(X_{1,(e_j,j)}\) misses every \(Y\)-source. Suppose it lands at \(X_{2,(h,j)}\). At original embedding \((s,0)\) with \(s\ne h+2-e_j\), take the slice through this latter state. It too misses every \(Y\)-source and has only one \(X_2\)-source. Composition gives the singleton from the selected \(X_1\) to \(Y_{j+1}\). Translate and transpose. For \(X_2\) subtract the known indicators from an image containing such a target. What remains is one indicator or an adjacent pair in a cyclic triple. The sum of two pairs minus the third gives twice one indicator.
For \(p=3,7\) the joint multiplier after tensoring is \(R_p^9\otimes C_p\), by expanding in a free basis of \(R_p^9\) and testing on \(1\otimes I_i\). Here \(R_p=R\otimes\Z_p\). Conjugate by the witness and apply \eqref{eq:inverse}. This costs \(p^{3v_p(D)}\) in either direction. Splitting the original factor has integral forward map and inverse denominator 63. Thus each slice costs \(p^{4v_p(D)}\), and the length-two calculation alone gives \(3^{16}7^8S\subseteq C\), independently of the sharper cancellation analysis. With \(f=3^{16}7^8\) this gives \(63 f=3^{18}7^9\) as a sufficient modulus for \eqref{eq:units} by applying evaluation to \(fA_i\subseteq I_i\).
\subsection{The ordinary blocks at seven}
For a field product of dimension \(n\) take the pairing of Section~\ref{sec:polar}. Enumerate ordered subspaces in echelon form with nonzero coordinate projections and multiply their basis vectors. Retain scalar multiplier by the nullity test of Section~\ref{sec:chains}. For an input pencil \(U\) and opposite space \(V\) take \(Z=(UV)^\perp\), impose \(UZ=V^\perp\), and put \(X=(VZ)^\perp\). Then \(X\supseteq U\), and \(XV=Z^\perp,\ XZ=V^\perp\) by inclusion both ways. Thus this one-sided count gives tight triples with a marked pencil preserving both products. Conversely every such pencil occurs. A triple stabilizer acts on \(X\) by scalars, so no further multiplicities are hidden. Subtracting the marked pencils in larger \(X\)'s gives the desired two-sided count. In the growth-one case \(X=U\) follows directly from Lemma~\ref{le:growth}.
For prime-field scalar blocks of degrees \(3,31,33,331,333\) the counts are \(3,27,90885,23303043,87915119548902\). Over the cubic coefficient field, blocks of one, two and three cubic coordinates give \(1,1,3\). For example the nonprincipal rows for degree nine have the following counts per fixed ordering, before restoring the axis multiplicities.
\begin{equation}
\begin{array}{c|rrrr}
 (a,b,c)&225&226&235&244\\\hline
 w&14653618434&255975&3655986&6977663\\\hline
 (a,b,c)&333&334&233&234\\\hline
 w&3892677684&1278285&29224185111366&17850554253
\end{array}
\end{equation}
For 233 and 234 the two one-sided sums are \(29339251584090\) and \(17868438567\). The subtractions are \(114414618717+651854007\) and \(17884314\), respectively, obtained by testing every two-space of the enlarged axis against the two products. Add the principal union \(87559884615\) after restoring labels. In the isolated depth-two cubic-residue block of the nonic at 7, the scalar coefficient order has radical a proper subspace of dimension \(0,1,2\). There are \(1+57+57=115\) choices. Applying \eqref{eq:rank} gives the sum 94494 used in Section~\ref{sec:end}.
\subsection{Restricting the split subtraction}\label{app:subtract}
To check Table~\ref{tb:high}, let \(S_{ab}\) be the single ordinary dual cubic scalar reference mass of full product with opposite residue dimensions \(a,b\). Let \(T_{cd}\) be the one-ordinary-factor count from \eqref{eq:flag}, and \(U_{cd}\) its two pure events. Use actual opposite affine dimensions, so an axis including its extra scalar has dimension larger by one. Their sums are \(128779/169,457460688,3604464\). A split can isolate either ordinary cubic. Isolating both would leave the last coordinate alone, contrary to \(\ell=2\). For either symmetric restriction \(P\) in the table the subtraction is
\begin{equation}
 \tfrac12\sum_{a,b,c,d} S_{ab}(T_{cd},U_{cd})\one_{P(a+c,b+d)} .
\end{equation}
This follows by adding dimensions on each labelled site and using \(2/4\) from \eqref{eq:part}. For ease of verification multiply both raw and subtracted columns by 169.
\begin{equation}
\begin{array}{c|rr}
 &169\,\mathrm{raw}&169\,\mathrm{split}\\\hline
 \min\ge5&38062854846641828088&514001636280\\
 \min\ge5\;(\mathrm{shared})&33481902330273528&6023862144\\
 (4,6)&47511404357804548992&54915653376\\
 (4,6)\;(\mathrm{shared})&70973263633379328&4610996208
\end{array}
\end{equation}
For \(\mathsf B\) the included raw masses of the six open dimensions in increasing order are
\begin{equation}\begin{gathered}
 4975974552520496772,\quad28745354098647327102,\quad9381296016133594596,\\
 16879681299670800,\quad0,\quad0 .
\end{gathered}\end{equation}
A zero here gives no upper bound. One can check the lower estimate without assuming an order on the summands by verifying at least the indicated partial mass for each of the six dimensions, using \eqref{eq:mobius} and stopping as soon as the threshold is reached. All other dimensions use the entire sum.
\subsection{Scalar projection subtotals}\label{app:scalar}
For completeness the numerators before and after the subtraction of unwanted stabilizers in Table~\ref{tb:cores} can be checked with the following common denominators. The penultimate column is the uncorrected numerator and the last column is the amount to subtract.
\begin{equation}\label{eq:acd}
\begin{array}{c|rrr}
 &d&d\,\mathrm{raw}&d\,\mathrm{correction}\\\hline
 \mathsf A&338&516717109075702336665&4807191291\\
 \mathsf C&456976&752696119186083638955&74382687399435\\
 \mathsf D&2704&21220818380026393275&1171477964427
\end{array}
\end{equation}
Here are two reductions of the required sums. In \(\mathsf A\) write \(P_i=(V_i,0)+k(1,1)\) on \(K^2\times k\). For full pair projections to \(K^2\), set the covectors on the last two distinguished generators to zero by radical translations. Given the remaining covectors on those two axes, equation \eqref{eq:rank} determines the first covector uniquely on spanning products. Retain the residual equation for every dependent product and the rational scalar equation on the two generators. In shape 334 the three maps have domain and target dimensions \((2,2),(3,5),(3,5)\). Up to common nonzero scaling the first map and the shallow functional have 48 possibilities. For each use both three-dimensional subspace inversions on the same remaining kernel, with coefficients \(1,-1,3,-27\). In \(\mathsf B\) retain the rational radical component as an unknown in place of the shallow functional. In either case one may exchange the two cubic factors and apply each Frobenius simultaneously on all three sites, restoring orbit sizes.
In \(\mathsf C\) project to the dual cubic \(D\) and the two shallow fields \(S_0\). The normalized subspace counts are \(194,177\) respectively. Full deep product requires the three residue dimensions in \(D\) to sum to at least five. On either factor put \(A_i=(P_jP_k)^\perp\). The inverse product scalar \(\lambda\) must be a unit orthogonal to \(\sum_i A_iP_i^\perp\), precisely the condition \(\lambda A_i\subseteq P_i\). On complements of \(\lambda A_i\) use the tensor \(\chi(\lambda^{-1}xyz)\) and the extended-slice intersection test of Section~\ref{sec:last}. Enumerate identifications by the invertible matrices on these complements. Sorting the dimensions gives 32 shapes including the zero quotient. For \(\mathsf D\) use the same test with the last form \eqref{eq:witt}, keeping every actual choice of the marked trace direction. These procedures can also be replaced throughout by \eqref{eq:rank} without symmetry compression.
\subsection{Reading the numerical tables}\label{app:tables}
The accompanying tables give the sharp determinantal bounds at the three sites, the cubic unit words, the distribution in \eqref{eq:both}, the projection masses, and the disjoint profile counts. Here are conventions for using them. In the word table the three coefficients are in the integral basis of Appendix~\ref{app:field}. The last three entries mean a sign times the two powers in \eqref{eq:gens}. For each Picard row multiply the number of orders by twice the square of the Picard order. Twists have already been included. To recover the trace columns use \(222,111\) only. The noncone tables already include the orientations and all allowed 7-data.
For the two residue restrictions and their single-factor control, group the flags of \eqref{eq:flag} by the three residue dimensions, the two edge dimensions \(e,f\) and the stabilizer order \(s\). The last two residue dimensions include the distinguished scalar. Write \(r=2\) for the two ordinary cubics, \(r=1\) for the control. The lift column and the shared column include orbit sizes. Their common multiplier is
\begin{equation}
 \frac{144\cdot26^r}{s}\,3^{e+f-6r}.
\end{equation}
To see the multiplier take residues \(P,Q,D,C\) of \(V,W,X,B'\), respectively, in \(N=K^r\). Then \(e=\dim(D+CQ)\) and \(f=\dim(D+CP)\) by taking residues of the products in \eqref{eq:flag}. The pure radical of \(V\) is the annihilator of \(D+CQ\). If \(s_P\) is the affine residue stabilizer, there are \(3^{3r-e}s_P/s_V\) normalizations of \(V\) with this residue. Indeed each residue stabilizer has \(3^{3r-e}\) lifts in \(1+V\), and \(s_V\) choices give the same space. For \(W\) use \(f,Q\). Simultaneous scaling of radical coefficients by a unit \(u\) of \(N\), followed on \(X,B'\) by multiplication by \(u^{-1}\), preserves the tests and scales the flag \(D\subseteq C\) by \(u^{-1}\). Thus restore \(26^r/s_{DC}\) flags. Substitution in the weight of Section~\ref{sec:flags} gives the displayed factor with \(s=s_Ps_Qs_{DC}\).
For \(S_{ab}\) take full product, indicated by \(T=3\). Give each row mass \(104\) times the lift sum divided by the stabilizer, distributed uniformly over distinct permutations of the three dimensions by polar symmetry. Here \(104=26\cdot 2^2\) is the residue unit order times the squared scalar stabilizer. For \(\mathsf B\) use the selected mass once per dimension triple. For the chain rows use the last tail count, restoring labelled placements as in \eqref{eq:h}. Unfilled entries encode no count.
\subsection{Reconstructing the sums}\label{app:reconstruction}
The numerical supplement gives the subdivisions and weights for Sections~\ref{sec:cores}--\ref{sec:end}. The following checks describe how to join them.
For the full products in \(\mathsf A,\mathsf B\), with stabilizer product \(s\), use respectively \(2704/s,5408/s\) times the lift sum including orbit sizes. For the six incomplete shapes use a single initial segment in each of four disjoint parts. For \(\mathsf C\) sum the 32 quotient numerators over \(6\cdot702^3\cdot676^3\). For \(\mathsf D\) a flag of codimension \(r=0,1,2\) contributes the factor \(312\,g_r/s\), where \(g_r=1,8,48\) counts surjections from a plane to a fixed \(r\)-space. These are raw masses. Apply \eqref{eq:part} before taking the ceiling in \(\mathsf B\). For the chains divide the counts of starts by \eqref{eq:chainweight} before permuting axes.
In Table~\ref{tb:cone} compare order multiplicities at each fixed field, depth pair, residue partition pair and joint Picard order with Section~\ref{sec:count}. The deep ordinary subtotals cover respectively \(847626,73242,46553,5358\) orders. Write \(w_3,w_7\) for weak sums over orders per twist and \(t\) for the number of twists still to be restored. On a completed ordinary row the contribution is \(2h^2t w_3w_7\). Multiplying again by the number of orders would repeat them. Keep the scalar term \(\mathsf H\) symbolic. Outside the cone use the admitted lifts in place of \(h^2\) and restore only missing orientations. For instance in 444 the two labels give 6 and 15 disjoint leading solutions at 3, each with \(81+27\cdot9+81=405\) pairs. Although their projections at 7 may intersect, the matched pairs are disjoint.


\begin{thebibliography}{99}
\bibitem{bh} Manjul Bhargava, \emph{Higher composition laws I: A new view on Gauss composition, and quadratic generalizations}, Annals of Mathematics (2) \textbf{159} (2004), 217--250. \doi{10.4007/annals.2004.159.217}.
\bibitem{lm} C. G. Latimer and C. C. MacDuffee, \emph{A correspondence between classes of ideals and classes of matrices}, Annals of Mathematics (2) \textbf{34} (1933), 313--316. \doi{10.2307/1968204}.
\bibitem{exact} Chunqing Liu and Chuyu Liu, \emph{Exact Catalysis and Galois Orbits in Arithmetic Tensor Geometry}, \hxn{2612.07845v1} (2026).
\bibitem{disc} Chunqing Liu and Chuyu Liu, \emph{Discriminant Divisibility in Quadratic Tensor Catalysis and Finite Metric Realizations}, \hxn{2612.09130v1} (2026).
\bibitem{width} Chunqing Liu and Chuyu Liu, \emph{Exact Catalyst Widths for Galois Groups \(C_p\times C_{p^a}\)}, \hxn{2612.10521v1} (2026).
\bibitem{comp} Chunqing Liu and Chuyu Liu, \emph{Compatible Lattices and Rectangular Amplifications of Integral Composition Tensors}, \hxn{2612.10575v1} (2026).
\bibitem{quad} Chunqing Liu and Chuyu Liu, \emph{Integral Classes of Quadratic Catalysts Attaining All Determinantal Bounds}, \hxn{2612.10620v1} (2026).
\bibitem{image} Chunqing Liu and Chuyu Liu, \emph{Finite Image Lattices and Decidability of Integral Tensor Conversion in Equal Effective Formats}, \hxn{2612.10652v1} (2026).
\bibitem{icm} Stefano Marseglia, \emph{Computing the ideal class monoid of an order}, \arxiv{1805.09671v3} (2020).
\bibitem{local} Stefano Marseglia, \emph{Local isomorphism classes of fractional ideals of orders in \'etale algebras}, \arxiv{2311.18571v2} (2025).
\bibitem{ant} J. S. Milne, \emph{Algebraic Number Theory}, version 3.08 (2020). \url{https://www.jmilne.org/math/CourseNotes/ANT.pdf}.
\bibitem{cft} J. S. Milne, \emph{Class Field Theory}, version 4.03 (2020). \url{https://www.jmilne.org/math/CourseNotes/CFTc.pdf}.
\bibitem{ram} Samrith Ram, \emph{Subspace profiles over finite fields and \(q\)-Whittaker expansions of symmetric functions}, Forum of Mathematics, Sigma \textbf{14} (2026), e48, 1--24. \doi{10.1017/fms.2026.10193}.
\bibitem{taussky} Olga Taussky, \emph{On a theorem of Latimer and MacDuffee}, Canadian Journal of Mathematics \textbf{1} (1949), 300--302. \doi{10.4153/CJM-1949-026-1}.
\end{thebibliography}
\end{document}